\documentclass[a4paper,reqno,10pt]{amsart}
\usepackage[dvipsnames]{xcolor}
\usepackage{a4wide,tikz-cd}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=Maroon,citecolor=RoyalBlue,urlcolor=RoyalBlue]{hyperref}

\numberwithin{equation}{section}

\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=\textup{(\arabic*)}}
\setlist[enumerate,2]{label=\textup{(\alph*)},ref=\textup{(\alph*)}}

\theoremstyle{plain}
\newtheorem{introthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{setup}[theorem]{Setup}

\newtheorem{observation}[theorem]{Observation}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Mod}{\mathsf{Mod}\,}
\newcommand{\modcat}{\mathsf{mod}\,}
\newcommand{\Dcat}{\mathsf{D}}
\newcommand{\Db}{\mathsf{D}^{\mathrm{b}}}
\newcommand{\Dbd}{\mathsf{D}_{\mathrm{bd}}}
\newcommand{\Dsg}{\mathsf{D}_{\mathrm{sg}}}
\newcommand{\per}{\mathsf{per}\,}
\newcommand{\thick}{\mathsf{thick}\,}
\newcommand{\Loc}{\mathsf{Loc}\,}

\DeclareMathOperator{\Hom}{Hom}
\newcommand{\RHom}{\mathbf{R}\!\operatorname{Hom}}
\DeclareMathOperator{\End}{End}
\newcommand{\REnd}{\mathbf{R}\!\operatorname{End}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\HH}{HH}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\ins}{ins}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\incl}{incl}
\DeclareMathOperator{\chark}{char}

\newcommand{\uHom}{\underline{\operatorname{Hom}}}
\newcommand{\uEnd}{\underline{\operatorname{End}}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Lotimes}{\otimes^{\mathbf{L}}}
\newcommand{\dH}{\mathrm{d}_{\mathrm{H}}}

\title[Counterexamples to the Auslander--Reiten conjecture]{Counterexamples to the Auslander--Reiten conjecture via algebraic spheres and path fibrations}
\author{Haruhisa Enomoto}
\address{Parakeet Inc., Japan}
\email{haruhisa.enomoto.math@gmail.com}
\subjclass[2020]{16E30, 16E35, 16E40, 16G10}
\keywords{Auslander--Reiten conjecture, singularity category, exceptional object, presilting object, Hochschild cohomology, triangular matrix algebra, differential graded algebra}

\begin{document}

\begin{abstract}
We give a characteristic-zero construction of counterexamples to the Auslander--Reiten conjecture motivated by an analogy with algebraic topology: starting with a circle $S^1$, forming the join $S^1 * S^1 \cong S^3$, and killing its fundamental class via the based path fibration $PS^3 \to S^3$. First, for a nonnegatively graded self-injective algebra twisted by a scalar of infinite order, we take its mapping torus and obtain a module whose self-extensions match the cohomology of $S^1$. Next, we glue two such pairs into a join algebra, which shifts the self-extension to degree $3$, and lift it to a Hochschild $3$-cocycle. Finally, in characteristic zero, we realize the associated crossed extension inside a finite-dimensional algebra $\Lambda$ to kill all positive self-extensions. The resulting $\Lambda$-module is exceptional in both the bounded derived category and the singularity category, so its second and higher syzygies violate the conjecture and have no nonzero negative singular self-extensions.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

In \cite{AR}, Auslander and Reiten conjectured that for a finite-dimensional algebra $A$ over a field $k$, every finitely generated right $A$-module $M$ satisfying $\Ext^i_A(M, M \oplus A) = 0$ for all $i > 0$ is projective. After standing open for half a century, the conjecture was recently refuted by OpenAI \cite{OAR} over $\mathbb{F}_2(q, H_1, H_2)$, by Tang \cite{Tang} over every field containing a unit of infinite order, in particular every field of characteristic zero, by Kitamura \cite{Kit} for symmetric algebras over $\mathbb{Q}$, and by Chen \cite{Chen} for symmetric algebras over fields containing a unit of infinite order.

In this paper, we present a systematic characteristic-zero construction of counterexamples to the Auslander--Reiten conjecture guided by a direct analogy with algebraic topology:
\[
S^1 \longrightarrow S^1 * S^1 \cong S^3 \longleftarrow PS^3.
\]
Moreover, our construction gives an infinite family of counterexamples of a different singular-categorical type from the earlier examples above. Over a symmetric algebra, the stable category has Serre functor $\Omega$, so every nonprojective module $M$ satisfies $\Hom_{\Dsg(A)}(M, M[-1]) \cong D\uEnd_A(M) \neq 0$, and the earlier non-symmetric counterexamples in \cite{OAR, Tang} also have nonzero singular self-extensions in degree $-1$ (see Remark~\ref{rem:dichotomy}). By contrast, our counterexamples are exceptional in the singularity category $\Dsg(\Lambda) := \Db(\Lambda)/\per \Lambda$: they satisfy $\uEnd_\Lambda(M) \cong k$ and $\Hom_{\Dsg(\Lambda)}(M, M[n]) = 0$ for all $n \neq 0$, generating a fully faithful copy of $\Db(k)$ inside $\Dsg(\Lambda)$.

\medskip\noindent\textbf{Singularity categories, isotropy, and the topological blueprint.}
To explain the idea behind our construction, we first reformulate the Auslander--Reiten conjecture in the singularity category $\Dsg(A)$. Let $\Dbd(A)$ denote the thick subcategory of complexes $X \in \Db(A)$ with bounded derived dual, that is, $\RHom_A(X, A) \in \Db(A^{\op})$ (equivalently, $\Hom_{\Db(A)}(X, A[n]) = 0$ for all $n \gg 0$). Reformulating \cite[Lemma~2.1]{CHQW}, we show in Proposition~\ref{prop:arc-criterion} that the Auslander--Reiten conjecture fails for $A$ if and only if $\Dbd(A)/\per A$ contains a nonzero presilting object, that is, a nonzero object $Z$ with $\Hom_{\Dsg(A)}(Z, Z[i]) = 0$ for all $i > 0$. More concretely, if $N \in \modcat \Lambda$ lies in $\Dbd(\Lambda)$ and becomes nonzero and presilting in $\Dsg(\Lambda)$, then every sufficiently high syzygy $\Omega^j_\Lambda N$ violates the Auslander--Reiten conjecture.

To compute morphisms in $\Dsg(A)$, we use the comparison triangle of Chen and Wang \cite{CW}:
\[
X \Lotimes_A \RHom_A(X, A) \to \RHom_A(X, X) \to \RHom^{\mathrm{sg}}_A(X, X) \to (X \Lotimes_A \RHom_A(X, A))[1],
\]
where $H^n \RHom^{\mathrm{sg}}_A(X, X) \cong \Hom_{\Dsg(A)}(X, X[n])$. We say that $X \in \Db(A)$ is \emph{isotropic} if $X \Lotimes_A \RHom_A(X, A) \simeq 0$, or equivalently $\RHom_A(X, \nu X) \simeq 0$ for the derived Nakayama functor $\nu := - \Lotimes_A DA$ (Definition~\ref{def:isotropic} and Proposition~\ref{prop:isotropic-equiv}). For an isotropic object $X$, ordinary and singular self-extensions coincide in every degree, and $\thick(X) \to \Dsg(A)$ is fully faithful. In particular, any isotropic module $N \in \Dbd(\Lambda)$ with $\REnd_\Lambda(N) \simeq k$ is automatically nonprojective and exceptional in $\Dsg(\Lambda)$ (we call such an object a \emph{singular point} of $\Dbd(\Lambda)/\per \Lambda$), and every syzygy $\Omega^j_\Lambda N$ with $j \ge 0$ such that $\Ext^i_\Lambda(N, \Lambda) = 0$ for all $i > j$ is a counterexample to the Auslander--Reiten conjecture.

Thinking of the self-extension algebra $\Ext^*_A(X, X)$ of an isotropic object $X$ as the cohomology ring of a space, our goal is to build an isotropic module in $\Dbd(\Lambda)$ whose self-extensions match the cohomology of a contractible space, concentrated in degree $0$. We realize the three steps of $S^1 \to S^1 * S^1 \cong S^3 \leftarrow PS^3$ as follows.

\begin{enumerate}
\item \emph{Mapping torus ($S^1$).} In topology, if $Y$ is a path-connected space with finite-dimensional cohomology in each degree and a self-map $f \colon Y \to Y$ has no eigenvalue $1$ on $H^n(Y; k)$ for all $n > 0$, then the mapping torus of $f$ has the same cohomology as $S^1$. Algebraically, given a nonnegatively graded self-injective algebra $A \neq k$ with $A_0 = k$ and a scalar $q \in k^\times$ of infinite order, let $\sigma$ be the grading automorphism scaling degree $r$ by $q^r$, and form the mapping torus algebra
\[
B = \mathrm{T}(A, q) := \begin{pmatrix} A & A \oplus A_\sigma \\ 0 & A \end{pmatrix}.
\]
Using a Wang-type presentation, we obtain a two-dimensional isotropic module $V \in \Dbd(B)$ with $\Ext^*_B(V, V) \cong k \oplus k\tau$ ($\deg \tau = 1$) whose generator $\tau$ is induced by a derivation of $B$ (Proposition~\ref{prop:alg-circle}). We call such a pair $(B, V)$ a \emph{framed algebraic circle} (Definition~\ref{def:alg-circle}).

\item \emph{Double mapping cylinder and join ($S^1 * S^1 \cong S^3$).} One cannot kill a degree-$1$ extension class directly by inflating along a surjection of algebras, because inflation is injective on $\Ext^1$ (Remark~\ref{rem:inflation-ext1}). In topology, the join $S^1 * S^1 \cong S^3$ is the double mapping cylinder of the projections $S^1 \leftarrow S^1 \times S^1 \to S^1$, shifting the fundamental class to degree $3$. Algebraically, for algebras $A_1, A_2, A_0$ and bimodules $W_1, W_2$ projective on the left, we study cartesian modules over the gluing algebra
\[
\Gamma := \begin{pmatrix} A_1 & 0 & W_1 \\ 0 & A_2 & W_2 \\ 0 & 0 & A_0 \end{pmatrix}
\]
and prove a Mayer--Vietoris distinguished triangle (Theorem~\ref{thm:mv}). Specializing to two algebraic circles gives their join $(B_1 \star B_2, V_1 \star V_2)$ (Definition~\ref{def:join}), which remains isotropic in $\Dbd$, has self-extensions concentrated in degrees $0$ and $3$, and carries an explicit Hochschild $3$-cocycle $\eta$ lifting the degree-$3$ generator (Theorem~\ref{thm:join}). We call such a pair a \emph{framed algebraic $3$-sphere} (Definition~\ref{def:alg-three-sphere}).

\item \emph{Based path fibration ($PS^3 \to S^3$).} In rational homotopy theory, the based path fibration $PS^3 \to S^3$ has Sullivan model $(\bigwedge(c) \otimes k[u], d)$ with $|c| = 3$, $|u| = 2$, and $d(u) = c$ \cite{Sul}. In characteristic zero, the Leibniz rule $d(u^r) = r c u^{r-1}$ kills all positive-degree cohomology. Given a framed algebraic $3$-sphere $(\Gamma, X)$ with cocycle $\eta$, we construct a two-term differential graded algebra $Q(\Gamma, \eta)$ as a crossed extension representing $[\eta]$, and realize $Q(\Gamma, \eta)$ inside an ordinary finite-dimensional algebra $\Lambda = \Lambda(\Gamma, \eta)$ by adjoining a single scalar vertex $v$ with $\Lambda / \Lambda v\Lambda \cong \Gamma$. Inflating $X$ to a $\Lambda$-module $N$, we construct explicit insertion maps on a relative bar complex that realize the transgression multipliers $r \ge 1$ in $d(u^r) = r c u^{r-1}$ (Theorem~\ref{thm:insertion}). Since $\chark k = 0$, we obtain $\REnd_\Lambda(N) \simeq k$, and both isotropy and boundedness of the derived dual are preserved.
\end{enumerate}

\medskip\noindent\textbf{Main results.}
In our main theorem, we apply this three-step construction to obtain an infinite family of characteristic-zero counterexamples.

\begin{introthm}[{= Theorem~\ref{thm:family}}]\label{introthm:family}
Let $k$ be a field of characteristic zero. For $i = 1, 2$, let $A_i \neq k$ be a finite-dimensional nonnegatively graded self-injective $k$-algebra with $(A_i)_0 = k$, and let $q_i \in k^\times$ be an element of infinite multiplicative order. Put $B_i := \mathrm{T}(A_i, q_i)$ with its circle module $V_i \in \modcat B_i$, put $\Gamma := B_1 \star B_2$, let $\eta$ be the Hochschild $3$-cocycle of Proposition~\ref{prop:hh-lift}, put $\Lambda := \Lambda(\Gamma, \eta)$, and let $N$ be the inflation of $V_1 \star V_2$ to $\Lambda$. Then $N$ has dimension $8$, is isotropic and exceptional both in $\Db(\Lambda)$ and in $\Dsg(\Lambda)$, and satisfies $\Ext^2_\Lambda(N, \Lambda) \cong k^8$ and $\Ext^i_\Lambda(N, \Lambda) = 0$ for all $i \neq 0, 2$. Moreover, for every integer $j \ge 2$, the syzygy $M := \Omega^j_\Lambda N$ satisfies
\[
\pd_\Lambda M = \infty, \qquad \Ext^i_\Lambda(M, M \oplus \Lambda) = 0 \quad (i > 0), \qquad \uEnd_\Lambda(M) \cong k.
\]
\end{introthm}

Taking the smallest input $A_1 = A_2 = k[x]/(x^2)$ and $q_1 = q_2 = 2$ gives $\dim_k B_i = 8$, $\dim_k \Gamma = 112$, and $\dim_k \Lambda = 113^2 = 12{,}769$ (Remark~\ref{rem:smallest-numerics}).

Theorem~\ref{introthm:family} combines two general structural results. The first constructs a framed algebraic $3$-sphere as the join of two algebraic circles, over an arbitrary field $k$.

\begin{introthm}[{= Theorem~\ref{thm:join}}]\label{introthm:join}
Let $(B_1, V_1)$ and $(B_2, V_2)$ be algebraic circles, at least one of which is framed. Then their join $(B_1 \star B_2, V_1 \star V_2)$ is a framed algebraic $3$-sphere.
\end{introthm}

The second carries out the path-space step in characteristic zero.

\begin{introthm}[{= Theorem~\ref{thm:three-sphere}}]\label{introthm:three-sphere}
Let $k$ be a field of characteristic zero, and let $(\Gamma, X)$ be an algebraic $3$-sphere framed by $\eta \in \HH^3(\Gamma, \Gamma)$. Put $\Lambda := \Lambda(\Gamma, \eta)$, and let $N$ be the inflation of $X$ to $\Lambda$. Then $N$ is isotropic, lies in $\Dbd(\Lambda)$, satisfies $\REnd_\Lambda(N) \simeq k$, and is a singular point of $\Dbd(\Lambda)/\per \Lambda$. In particular, for every integer $j \ge 0$ such that $\Ext^i_\Gamma(X, \Gamma) = 0$ for all $i > j + 1$, the syzygy $\Omega^j_\Lambda N$ is a counterexample to the Auslander--Reiten conjecture.
\end{introthm}

Characteristic zero enters only in Theorem~\ref{introthm:three-sphere}, where the transgression multipliers $r \ge 1$ must be invertible. In characteristic $p > 0$, one has $\Ext^{2p}_\Lambda(N, N) \neq 0$.

\medskip\noindent\textbf{Organization of the paper.}
This paper is organized as follows. In Section~\ref{sec:arc}, we fix conventions, prove the bounded-dual presilting criterion for the Auslander--Reiten conjecture, and introduce isotropic objects and singular points. In Section~\ref{sec:circle}, we construct framed algebraic circles from mapping torus algebras. In Section~\ref{sec:gluing}, we develop the general cartesian gluing construction and its Mayer--Vietoris triangle. In Section~\ref{sec:join}, we specialize to the join of two pairs, construct the explicit Hochschild $3$-cocycle, and prove Theorem~\ref{introthm:join}. In Section~\ref{sec:dg}, we build the two-term differential graded algebra $Q(\Gamma, \eta)$ as a crossed extension and realize it by the ordinary algebra $\Lambda(\Gamma, \eta)$. In Section~\ref{sec:transgression}, we compute the self-extensions, regular dual, and isotropy of inflated modules, proving Theorem~\ref{introthm:three-sphere}. In Section~\ref{sec:family}, we deduce Theorem~\ref{introthm:family}. Finally, Appendix~\ref{app:mutation} explains conceptually how $\Lambda(\Gamma, \eta)$ realizes $Q(\Gamma, \eta)$ via mutation.

\medskip\noindent\textbf{Use of AI.}
The mathematical results and exposition in this paper were developed with the assistance of AI models in research sessions directed by the author, who guided the overall problem, conceptual framing, and scope. Gemini~4 Carbon proposed the $S^1 \to S^3 \leftarrow PS^3$ route, the dimension shift from $\HH^3$ to $\HH^2$, the conceptual account of $Q(\Gamma, \eta)$ and $\Lambda(\Gamma, \eta)$, and the direct cartesian Mayer--Vietoris formulation. Claude Fable~5.2 developed the bounded-dual presilting criterion, the isotropy framework and symmetric obstruction, the mapping torus and Wang triangle, and the initial proof outline. GPT-6.3 Astra developed the scalar-vertex algebra $\Lambda(\Gamma, \eta)$, the removal of the degree-$3$ class, the join derived endomorphisms, the periodic resolutions, insertion maps, and regular-dual arguments, the cochain proof of the Hochschild lift, the exact syzygy index, and the bibliographic and proof checks. Gemini~4 Neon assisted with manuscript drafting and exposition, and Claude Opus assisted with exposition review.

\section{The Auslander--Reiten conjecture, presilting objects, and isotropy}\label{sec:arc}

In this section, we reformulate the Auslander--Reiten conjecture in terms of the singularity category and introduce the notion of an isotropic object. First, we fix the conventions used throughout this paper.

\medskip\noindent\textbf{Conventions.}
Throughout this paper, let $k$ be a field. We do not assume that $\chark k = 0$ unless this is stated explicitly. All algebras are finite-dimensional unital associative algebras over $k$, and all unadorned tensor products $\otimes$ are taken over $k$. For an algebra $A$, we denote by $\modcat A$ the category of finite-dimensional right $A$-modules, by $\Mod A$ the category of all right $A$-modules, and by $D := \Hom_k(-, k)$ the $k$-duality. We identify left $A$-modules with right $A^{\op}$-modules, and $(A_1, A_2)$-bimodules with right $(A_1^{\op} \otimes A_2)$-modules.

All complexes are cohomological, with differentials of degree $+1$ and shifts given by $H^i(C[j]) = H^{i+j}(C)$. We denote by $\Dcat(\Mod A)$ the unbounded derived category, by $\Db(A) := \Db(\modcat A)$ the bounded derived category, by $\per A$ the full subcategory of perfect complexes, and by $\Dsg(A) := \Db(A)/\per A$ the singularity category. For a morphism $f$ in a triangulated category, we denote by $\cone(f)$ its mapping cone. For $M \in \modcat A$, we denote by $\Omega_A M$ its first syzygy, by $\pd_A M$ its projective dimension, and by $\uHom_A(M, Y)$ (resp.\ $\uEnd_A(M)$) the space of morphisms (resp.\ the endomorphism algebra) modulo those factoring through projective modules.

For $X \in \Db(A)$, we put $X^* := \RHom_A(X, A) \in \Dcat(\Mod A^{\op})$, and we denote by $\nu := - \Lotimes_A DA$ the Nakayama functor.

\medskip
For the rest of this section, let $A$ be a finite-dimensional $k$-algebra. We first recall the triangle comparing derived and singular morphisms.

\begin{definition}\label{def:three-hom}
For $X, Y \in \Db(A)$, we consider the canonical evaluation morphism in $\Dcat(\Mod k)$
\[
Y \Lotimes_A X^*
\xrightarrow{\ \ev\ }
\RHom_A(X, Y),
\]
and put $\RHom^{\mathrm{sg}}_A(X, Y) := \cone(\ev)$. Thus we obtain a distinguished triangle
\[
Y \Lotimes_A X^* \xrightarrow{\ \ev\ } \RHom_A(X, Y) \to \RHom^{\mathrm{sg}}_A(X, Y) \to (Y \Lotimes_A X^*)[1].
\]
Concretely, if $P \to X$ and $P' \to Y$ are bounded-above resolutions by finitely generated projective right $A$-modules, then $\RHom_A(X, Y)$ is represented by the product-totalized complex $\Hom^\bullet_A(P, P')$, the complex $Y \Lotimes_A X^*$ corresponds via $\ev$ to the subcomplex of graded maps that are zero on $P^a$ for all $a \ll 0$, and $\RHom^{\mathrm{sg}}_A(X, Y)$ is represented by the quotient of $\Hom^\bullet_A(P, P')$ by this subcomplex.
\end{definition}

The complex $\RHom^{\mathrm{sg}}_A(X, Y)$ computes morphisms in the singularity category.

\begin{proposition}[{\cite[Proposition~4.1, Theorem~4.3, Proposition~4.5]{CW}}]\label{fact:cw}
For all $X, Y \in \Db(A)$ and $n \in \mathbb{Z}$, there is a natural isomorphism
\[
H^n \RHom^{\mathrm{sg}}_A(X, Y) \cong \Hom_{\Dsg(A)}(X, Y[n]),
\]
and the morphism $\RHom_A(X, Y) \to \RHom^{\mathrm{sg}}_A(X, Y)$ induces on cohomology the canonical map
\[
\Hom_{\Db(A)}(X, Y[n]) \to \Hom_{\Dsg(A)}(X, Y[n]).
\]
\end{proposition}

Next, we introduce the subcategories and objects needed to formulate the Auslander--Reiten conjecture in $\Dsg(A)$.

\begin{definition}\label{def:arc-dbd}
\begin{enumerate}
\item We say that $A$ satisfies the \emph{Auslander--Reiten conjecture} \cite{AR} if every module $M \in \modcat A$ satisfying $\Ext^i_A(M, M \oplus A) = 0$ for all $i > 0$ is projective.
\item We put ${}^{\perp_{>0}} A := \{ M \in \modcat A \mid \Ext^i_A(M, A) = 0 \text{ for all } i > 0 \}$.
\item We put $\Dbd(A) := \{ X \in \Db(A) \mid X^* \in \Db(A^{\op}) \}$, the full subcategory of complexes with bounded derived dual. Equivalently, since $X^*$ always has bounded-below, degreewise finite-dimensional cohomology, $X \in \Dbd(A)$ if and only if $\Hom_{\Db(A)}(X, A[n]) = 0$ for all $n \gg 0$. Note that $\Dbd(A)$ is a thick subcategory of $\Db(A)$ containing $\per A$, thus the Verdier quotient $\Dbd(A)/\per A$ embeds fully faithfully into $\Dsg(A)$.
\item Let $\mathcal{T}$ be a $k$-linear triangulated category. A nonzero object $Z \in \mathcal{T}$ is called \emph{presilting} if $\Hom_{\mathcal{T}}(Z, Z[i]) = 0$ for all $i > 0$. An object $Z \in \mathcal{T}$ is called \emph{exceptional} if $\End_{\mathcal{T}}(Z) \cong k$ and $\Hom_{\mathcal{T}}(Z, Z[n]) = 0$ for all $n \neq 0$.
\end{enumerate}
\end{definition}

By using Proposition~\ref{fact:cw}, we can now characterize the failure of the Auslander--Reiten conjecture in terms of $\Dbd(A)/\per A$.

\begin{proposition}\label{prop:arc-criterion}
For a finite-dimensional $k$-algebra $A$, the following are equivalent.
\begin{enumerate}
\item The Auslander--Reiten conjecture fails for $A$.
\item The category $\Dbd(A)/\per A$ contains a presilting object.
\end{enumerate}
More precisely, the objects of $\Dbd(A)/\per A$ are precisely the shifts $M[m]$ with $M \in {}^{\perp_{>0}} A$ and $m \in \mathbb{Z}$, and a module $M \in {}^{\perp_{>0}} A$ is a counterexample to the Auslander--Reiten conjecture if and only if its image in $\Dbd(A)/\per A$ is presilting.
\end{proposition}

\begin{proof}
Let $X \in \Dbd(A)$, and take a bounded-above resolution $P \to X$ by finitely generated projective modules. Take an integer $m$ such that $H^a(X) = 0$ for all $a < m$ and $\Hom_{\Db(A)}(X, A[n]) = 0$ for all $n > -m$, and put $M_m := \coker(P^{m-1} \to P^m)$. The brutal truncation $P^{\ge m+1}$ is perfect, and the quotient complex has cohomology concentrated in degree $m$, where it is $M_m$. Thus we obtain a distinguished triangle
\[
P^{\ge m+1} \longrightarrow X \longrightarrow M_m[-m] \longrightarrow P^{\ge m+1}[1].
\]
The dual of $P^{\ge m+1}$ is concentrated in degrees at most $-m - 1$. For every $i > 0$, applying $\Hom_{\Db(A)}(-, A[i - m])$ gives
\[
\Ext^i_A(M_m, A) \cong \Hom_{\Db(A)}(X, A[i - m]) = 0.
\]
Hence $M_m \in {}^{\perp_{>0}} A$ and $X \cong M_m[-m]$ in $\Dbd(A)/\per A$. Conversely, every shift of a module in ${}^{\perp_{>0}} A$ clearly belongs to $\Dbd(A)$.

Next, let $M \in {}^{\perp_{>0}} A$ and put $M^\vee := \Hom_A(M, A)$. Then $M^*$ is quasi-isomorphic to $M^\vee$ in degree $0$. For every $Y \in \modcat A$, we have
\[
H^{-j}(Y \Lotimes_A M^*) \cong \Tor^A_j(Y, M^\vee) \quad (j \ge 0),
\qquad
H^{>0}(Y \Lotimes_A M^*) = 0.
\]
By Definition~\ref{def:three-hom} and Proposition~\ref{fact:cw}, we obtain an exact sequence
\[
Y \otimes_A M^\vee \xrightarrow{\ H^0(\ev)\ } \Hom_A(M, Y) \longrightarrow \Hom_{\Dsg(A)}(M, Y) \longrightarrow 0
\]
and isomorphisms $\Ext^i_A(M, Y) \xrightarrow{\sim} \Hom_{\Dsg(A)}(M, Y[i])$ for all $i > 0$. The map $H^0(\ev)$ sends $y \otimes f$ to $m' \mapsto y f(m')$, whose image consists precisely of the maps factoring through finitely generated projective modules. Thus $\Hom_{\Dsg(A)}(M, Y) \cong \uHom_A(M, Y)$. In particular, $M \cong 0$ in $\Dsg(A)$ if and only if $M$ is projective. Taking $Y = M$ and using that $\Dbd(A)/\per A \hookrightarrow \Dsg(A)$ is fully faithful, we see that $M$ is a counterexample to the Auslander--Reiten conjecture if and only if its image in $\Dbd(A)/\per A$ is presilting. Since shifts preserve presilting objects, the equivalence of \textup{(1)} and \textup{(2)} follows.
\end{proof}

Note that Proposition~\ref{prop:arc-criterion} is a reformulation of \cite[Lemma~2.1]{CHQW} and the accompanying discussion of the singular presilting conjecture.

In general, $\Ext^i_A(X, X) = 0$ for all $i > 0$ does not imply $\Hom_{\Dsg(A)}(X, X[i]) = 0$ because of the term $X \Lotimes_A X^*$ in Definition~\ref{def:three-hom}. The following definition isolates the objects for which this obstruction disappears.

\begin{definition}\label{def:isotropic}
An object $X \in \Db(A)$ is called \emph{isotropic} if $X \Lotimes_A X^* \simeq 0$ in $\Dcat(\Mod k)$.
\end{definition}

We have the following equivalent characterizations of isotropic objects.

\begin{proposition}\label{prop:isotropic-equiv}
Let $X \in \Db(A)$. Then the following are equivalent.
\begin{enumerate}
\item $X$ is isotropic.
\item $\RHom_A(X, \nu X) \simeq 0$.
\item $Z \Lotimes_A Y^* \simeq 0$ for all $Y, Z \in \thick(X)$.
\item The localization functor restricts to a fully faithful functor $\thick(X) \to \Dsg(A)$.
\item The canonical map $\Hom_{\Db(A)}(X, X[n]) \to \Hom_{\Dsg(A)}(X, X[n])$ is bijective for every $n \in \mathbb{Z}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} $\Leftrightarrow$ \textup{(2)}: Take a bounded-above resolution $P \to X$ by finitely generated projective modules. The natural duality isomorphisms on the terms assemble to give
\[
D(X^*) \simeq D\Hom^\bullet_A(P, A) \cong P \otimes_A DA \simeq \nu X.
\]
By derived tensor--Hom adjunction, for every $Y \in \Db(A)$ we have
\[
D(Y \Lotimes_A X^*) \simeq \RHom_A(Y, D(X^*)) \simeq \RHom_A(Y, \nu X).
\]
Since $D$ detects acyclicity, taking $Y = X$ gives the equivalence.

\smallskip
\noindent\textup{(1)} $\Leftrightarrow$ \textup{(3)}: With either variable fixed, the full subcategory of objects on which $Z \Lotimes_A Y^*$ is acyclic is thick by exactness and additivity. Starting from $X \Lotimes_A X^* \simeq 0$, we first fix $Z = X$ and vary $Y$ to obtain $X \Lotimes_A Y^* \simeq 0$ for all $Y \in \thick(X)$, and then vary $Z$ to obtain \textup{(3)}. The converse is clear.

\smallskip
\noindent\textup{(3)} $\Rightarrow$ \textup{(4)} $\Rightarrow$ \textup{(5)} $\Rightarrow$ \textup{(1)}: Assume \textup{(3)}. For all $Y, Z \in \thick(X)$, we have $Z \Lotimes_A Y^* \simeq 0$, hence $\RHom_A(Y, Z) \to \RHom^{\mathrm{sg}}_A(Y, Z)$ is an isomorphism in $\Dcat(\Mod k)$ by Definition~\ref{def:three-hom}. By Proposition~\ref{fact:cw}, this implies \textup{(4)}. The implication \textup{(4)} $\Rightarrow$ \textup{(5)} is immediate. Finally, assume \textup{(5)}. By Proposition~\ref{fact:cw}, the morphism $\RHom_A(X, X) \to \RHom^{\mathrm{sg}}_A(X, X)$ induces an isomorphism on all cohomology groups. By the distinguished triangle in Definition~\ref{def:three-hom}, the complex $X \Lotimes_A X^*$ is acyclic, which gives \textup{(1)}.
\end{proof}

Combining Propositions~\ref{prop:arc-criterion} and~\ref{prop:isotropic-equiv} gives the target conditions that we will realize in Section~\ref{sec:transgression}.

\begin{corollary}\label{cor:target}
Let $N \in \modcat A$ satisfy the following conditions.
\begin{enumerate}
\item $N \in \Dbd(A)$.
\item $N$ is isotropic.
\item $\REnd_A(N) \simeq k$.
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The object $N$ is exceptional in $\Dsg(A)$, the category $\thick(N) \simeq \Db(\modcat k)$ embeds fully faithfully into $\Dsg(A)$, and $\pd_A N = \infty$.
\item For every integer $j \ge 0$ such that $\Ext^i_A(N, A) = 0$ for all $i > j$, putting $M := \Omega^j_A N$, we have $\pd_A M = \infty$, $\Ext^i_A(M, M \oplus A) = 0$ for all $i > 0$, and $\uEnd_A(M) \cong k$.
\end{enumerate}
\end{corollary}

\begin{proof}
\textup{(a)} By \textup{(3)}, the functor $- \otimes N \colon \Db(\modcat k) \to \Db(A)$ is fully faithful on shifts of $k$. Since every bounded complex of $k$-vector spaces is isomorphic in $\Db(\modcat k)$ to the direct sum of its shifted cohomology groups, $- \otimes N$ is fully faithful. Its essential image is thick because $\Db(\modcat k)$ is idempotent complete, thus it coincides with $\thick(N)$. By Proposition~\ref{prop:isotropic-equiv}, $\thick(N)$ embeds fully faithfully into $\Dsg(A)$. In particular, $N$ is exceptional and nonzero in $\Dsg(A)$, hence $\pd_A N = \infty$.

\smallskip
\noindent\textup{(b)} Let $j \ge 0$ be an integer such that $\Ext^i_A(N, A) = 0$ for all $i > j$. By dimension shifting, we have $\Ext^i_A(M, A) \cong \Ext^{i+j}_A(N, A) = 0$ for all $i > 0$, thus $M \in {}^{\perp_{>0}} A$. Since projective modules are zero in $\Dsg(A)$, we have $M \cong N[-j]$ in $\Dsg(A)$. In particular, $M$ is nonzero in $\Dsg(A)$, hence $\pd_A M = \infty$. By the comparison in the proof of Proposition~\ref{prop:arc-criterion}, we obtain $\Ext^i_A(M, M) \cong \Hom_{\Dsg(A)}(N, N[i]) = 0$ for all $i > 0$ and $\uEnd_A(M) \cong \End_{\Dsg(A)}(N) \cong k$.
\end{proof}

To distinguish the objects in Corollary~\ref{cor:target} from earlier counterexamples, we introduce the following terminology.

\begin{definition}\label{def:singular-point}
An object $Z \in \Dbd(A)/\per A$ is called a \emph{singular point} if it is exceptional in $\Dsg(A)$.
\end{definition}

Next, we compare singular points with the negative singular self-extensions of earlier counterexamples.

\begin{remark}\label{rem:dichotomy}
For every $M \in {}^{\perp_{>0}} A$, put $M^\vee := \Hom_A(M, A)$. Then $M^* \simeq M^\vee$ is concentrated in degree $0$. Since $H^{<0} \RHom_A(M, M) = 0$, Definition~\ref{def:three-hom} and Proposition~\ref{fact:cw} give
\[
\Hom_{\Dsg(A)}(M, M[-1]) \cong \ker\bigl(M \otimes_A M^\vee \xrightarrow{\ \ev\ } \End_A(M)\bigr)
\]
and
\[
\Hom_{\Dsg(A)}(M, M[-n]) \cong \Tor^A_{n-1}(M, M^\vee) \quad (n \ge 2).
\]
In particular, if $M$ is a counterexample to the Auslander--Reiten conjecture, then $M$ is a singular point if and only if all of these negative singular self-extension groups are zero and $\uEnd_A(M) \cong k$.

By contrast, the earlier counterexamples cited in Section~\ref{sec:intro} all admit a nonzero singular self-extension in degree $-1$. For the symmetric algebras of \cite{Kit,Chen}, the stable category has Serre functor $\Omega$ \cite[Lemma~2.3]{Chen}, hence $\Hom_{\Dsg(A)}(M, M[-1])$ is dual to $\uEnd_A(M) \neq 0$. The non-symmetric examples also satisfy $\Hom_{\Dsg(A)}(M, M[-1]) \neq 0$: this follows from \cite[Proposition~6.2]{Tang} and \cite[Theorem~4.11]{CW} for \cite{Tang}, from \cite{OAR}, and from \cite[Proposition~8.1]{Kit} and \cite[Theorem~2.7(3)]{Chen} for the intermediate triangular stages of \cite{Kit,Chen}.
\end{remark}

\begin{remark}\label{rem:isotropy-constraints}
We note three basic constraints on isotropy.
\begin{enumerate}
\item If $A$ is symmetric, then $\nu X \cong X$ for all $X \in \Db(A)$. By Proposition~\ref{prop:isotropic-equiv}, there is no nonzero isotropic object in $\Db(A)$.
\item If $A$ is local, then there is no nonzero isotropic object $X \in \Dbd(A)$. Indeed, if $X \neq 0$, then letting $b$ be the maximal degree with $H^b(X) \neq 0$, we have $H^b(\nu X) \cong H^b(X) \otimes_A DA \neq 0$, thus $X^* \not\simeq 0$. Letting $a$ be the maximal degree with $H^a(X^*) \neq 0$, we obtain $H^{a+b}(X \Lotimes_A X^*) \cong H^b(X) \otimes_A H^a(X^*) \neq 0$.
\item Isotropy depends on the representative in $\Db(A)$ rather than only on its class in $\Dsg(A)$. For example, $N \oplus A \cong N$ in $\Dsg(A)$, but $A \Lotimes_A A^* \simeq A$.
\end{enumerate}
\end{remark}

We close this section with a small example in which all three complexes of Definition~\ref{def:three-hom} are nonzero.

\begin{example}\label{ex:dual-numbers}
Let $A = k[x]/(x^2)$ and $X = k$. Then $H^n(k \Lotimes_A k^*) \cong k$ for all $n \le 0$, $H^n \RHom_A(k, k) \cong k$ for all $n \ge 0$, and $\ev$ is zero on $H^0$. Thus $H^n \RHom^{\mathrm{sg}}_A(k, k) \cong k$ for all $n \in \mathbb{Z}$. In particular, $k$ is neither isotropic nor presilting in $\Dsg(A)$.
\end{example}

\section{Algebraic circles from a mapping torus}\label{sec:circle}

Recall that for a continuous self-map $f \colon Y \to Y$ of a topological space, the mapping torus is the quotient space $T_f := (Y \times [0, 1]) / ((y, 1) \sim (f(y), 0))$, so that for a single point we have $T_{\id_{\mathrm{pt}}} \cong S^1$. Its cohomology fits into the Wang sequence
\[
\cdots \to H^n(T_f) \to H^n(Y) \xrightarrow{\ 1 - f^*\ } H^n(Y) \to H^{n+1}(T_f) \to \cdots
\]
\cite[Example~2.48]{Hat}. In this section, we first define a general algebraic mapping torus and prove its Wang presentation, and then specialize to a nonnegatively graded self-injective algebra twisted by a scalar of infinite order.

\begin{definition}\label{def:mapping-torus}
Let $A$ be a finite-dimensional $k$-algebra, and let $\sigma \in \Aut_k(A)$ be a $k$-algebra automorphism. We denote by $A_\sigma$ the $A$-bimodule with underlying left $A$-module $A$ and twisted right action $x \cdot a := x \sigma(a)$. For $U \in \modcat A$, put $U_\sigma := U \otimes_A A_\sigma$, which is identified with $U$ equipped with the right action $u \cdot a := u \sigma(a)$.

We define the \emph{mapping torus algebra}
\[
\mathrm{T}(A, \sigma) := \begin{pmatrix} A & A \oplus A_\sigma \\ 0 & A \end{pmatrix},
\]
with standard diagonal idempotents $e_1, e_2$, which has $\dim_k \mathrm{T}(A, \sigma) = 4 \dim_k A$. We denote by $\mathsf{a}, \mathsf{b} \in e_1 \mathrm{T}(A, \sigma) e_2$ the elements $(1, 0)$ and $(0, 1)$ generating the summands $A$ and $A_\sigma$, respectively. We identify a right $\mathrm{T}(A, \sigma)$-module with a quadruple $(U, U'; f, g)$ consisting of $U, U' \in \modcat A$ and $A$-linear maps $f \colon U \to U'$ and $g \colon U_\sigma \to U'$, corresponding to the actions of $\mathsf{a}$ and $\mathsf{b}$. Finally, putting $B := \mathrm{T}(A, \sigma)$, we denote by $i_1 := - \otimes_A e_1 B$ and $i_2 := - \otimes_A e_2 B$ the induction functors $\modcat A \to \modcat B$, explicitly
\[
i_1 U = (U, U \oplus U_\sigma; \incl, \incl), \qquad i_2 U' = (0, U'; 0, 0).
\]
Since $e_1 B$ and $e_2 B$ are free as left $A$-modules, both functors $i_1$ and $i_2$ are exact, preserve projectives, and are left adjoint to the restriction functors $(-)e_1$ and $(-)e_2$, respectively.
\end{definition}

In this general setting, modules with $f = \id_U$ admit a short presentation by induced modules, giving a Wang-type distinguished triangle.

\begin{lemma}[Wang presentation]\label{lem:wang}
In the setting of Definition~\ref{def:mapping-torus}, put $B := \mathrm{T}(A, \sigma)$, and let $Z = (U, U; \id_U, g)$ be a right $B$-module. Then there is a short exact sequence in $\modcat B$
\[
0 \to i_2(U_\sigma) \to i_1(U) \to Z \to 0,
\]
where the first map sends $x \in U_\sigma$ to $(-g(x), x) \in U \oplus U_\sigma$ and the second map is $\id_U$ at vertex $1$ and $(y, x) \mapsto y + g(x)$ at vertex $2$. Moreover, for every right $B$-module $Z' = (U_1', U_2'; f', g')$, there is a distinguished triangle in $\Dcat(\Mod k)$
\[
\RHom_B(Z, Z') \to \RHom_A(U, U_1') \to \RHom_A(U_\sigma, U_2') \to \RHom_B(Z, Z')[1],
\]
whose middle map is induced by $s \mapsto g' \circ s_\sigma - f' \circ s \circ g$.
\end{lemma}

\begin{proof}
Viewing right $B$-modules via their vertex-$1$ and vertex-$2$ spaces (with the actions of $\mathsf{a}$ and $\mathsf{b}$ as the top and bottom horizontal arrows), consider the diagram
\[
\begin{tikzcd}[column sep=large]
0 \arrow[r, shift left] \arrow[r, shift right] \arrow[d]
  & U_\sigma \arrow[d, "{x \mapsto (-g(x), x)}"] \\
U \arrow[r, shift left, "\incl_1"] \arrow[r, shift right, "\incl_2"'] \arrow[d, "\id_U"']
  & U \oplus U_\sigma \arrow[d, "{(y, x) \mapsto y + g(x)}"] \\
U \arrow[r, shift left, "\id_U"] \arrow[r, shift right, "g"']
  & U
\end{tikzcd}
\]
Here $\incl_1$ and $\incl_2$ denote the canonical inclusions into $U \oplus U_\sigma$, and the bottom horizontal arrows ($\incl_2$ and $g$) are viewed as $A$-linear maps out of the twisted module $U_\sigma$ as in Definition~\ref{def:mapping-torus}. The two inclusions compose with $(y, x) \mapsto y + g(x)$ to give $\id_U$ and $g$, respectively, thus the bottom vertical pair defines a surjective morphism $i_1(U) \to Z$ in $\modcat B$. Its kernel is zero at vertex $1$ and consists at vertex $2$ of the pairs $(-g(x), x)$ for $x \in U_\sigma$, which is isomorphic to $U_\sigma$ as a right $A$-module. Thus the kernel is identified with $i_2(U_\sigma)$, giving the short exact sequence.

Applying $\RHom_B(-, Z')$ to this sequence and using the adjunctions in Definition~\ref{def:mapping-torus}, we obtain the distinguished triangle. To identify the middle map, take a projective resolution $P \to U$ over $A$ and lift $g$ to a chain map $\widetilde{g} \colon P_\sigma \to P$. Then $i_2(U_\sigma) \to i_1(U)$ lifts to $i_2(P_\sigma) \to i_1(P)$ given at vertex $2$ by $(-\widetilde{g}, \id_{P_\sigma})$. The adjoint of a cochain $s \colon P \to U_1'$ has second component $(f' \circ s, g' \circ s_\sigma)$. Precomposing with $(-\widetilde{g}, \id_{P_\sigma})$ gives $g' \circ s_\sigma - f' \circ s \circ \widetilde{g}$, which induces the claimed map.
\end{proof}

To construct algebraic circles, we specialize Definition~\ref{def:mapping-torus} to a graded self-injective algebra twisted by a scalar of infinite order.

\begin{setup}\label{setup:circle}
Let $\ell \ge 1$ be an integer, and let $A = \bigoplus_{r=0}^{\ell} A_r$ be a finite-dimensional graded self-injective $k$-algebra with $A_0 = k$ and $A_\ell \neq 0$. Since $A$ is local with radical $A_{>0}$ and simple module $k$, the indecomposable injective module $A_A$ has one-dimensional socle, thus $0 \neq A_\ell \subseteq \soc(A_A)$ gives $\soc(A_A) = A_\ell$. Take a scalar $q \in k^\times$ of infinite multiplicative order, and define a graded algebra automorphism $\sigma \in \Aut_k(A)$ by $\sigma(a) := q^r a$ for $a \in A_r$. Put $B = \mathrm{T}(A, q) := \mathrm{T}(A, \sigma)$ as in Definition~\ref{def:mapping-torus}.

When $U \in \modcat A$ is graded, we have an isomorphism of right $A$-modules $\varphi_U \colon U_\sigma \xrightarrow{\sim} U$ given by $\varphi_U(u) := q^{-\deg u} u$ on homogeneous elements $u \in U$. Viewing the simple module $k = A/A_{>0}$ as concentrated in degree $0$, we put
\[
V(\zeta) := (k, k; \id_k, \zeta \varphi_k)
\]
for each $\zeta \in k^\times$, and put $V := V(1)$. Note that $\dim_k V(\zeta) = 2$.
\end{setup}

Before stating the properties of $V(\zeta)$, recall that a $k$-derivation $\Delta \colon B \to B$ induces for any $W \in \modcat B$ a self-extension class $\Delta_W \in \Ext^1_B(W, W)$, represented by the extension $0 \to W \to W \oplus W \to W \to 0$ with right $B$-action $(y, x) \cdot r := (yr + x\Delta(r), xr)$.

\begin{proposition}\label{prop:alg-circle}
Assume Setup~\ref{setup:circle}. Then the following hold.
\begin{enumerate}
\item Using $\varphi_k \colon k_\sigma \xrightarrow{\sim} k$, let $\Theta := \varphi_k \circ (-)_\sigma \circ \varphi_k^{-1}$ denote the induced automorphism of $\RHom_A(k, k)$. On $\Ext^n_A(k, k)$, the map $\Theta$ acts by multiplication by $q^r$ on classes supported on a free generator of internal degree $r$ in a minimal graded projective resolution of $k$, where necessarily $r \ge n$. For all $\zeta, \zeta' \in k^\times$, there is a distinguished triangle in $\Dcat(\Mod k)$
\[
\RHom_B(V(\zeta), V(\zeta')) \to \RHom_A(k, k) \xrightarrow{\ \zeta' \Theta - \zeta\ } \RHom_A(k, k) \to \RHom_B(V(\zeta), V(\zeta'))[1].
\]
In particular, $\Ext^n_B(V, V) \cong k$ for $n = 0, 1$ and $\Ext^n_B(V, V) = 0$ for all other $n$, and $\RHom_B(V(\zeta), V(\zeta q^m)) \simeq 0$ for every integer $m > 0$.
\item For every $\zeta \in k^\times$, $\Ext^n_B(V(\zeta), B) = 0$ for $n \neq 1$, and $\Ext^1_B(V(\zeta), B) \cong D V(\zeta q^\ell)$ as left $B$-modules (in particular, $\dim_k \Ext^1_B(V(\zeta), B) = 2$). Equivalently, $\nu V(\zeta) \cong V(\zeta q^\ell)[1]$ in $\Db(B)$.
\item For every $\zeta \in k^\times$, the module $V(\zeta)$ is isotropic. In particular, $\Hom_{\Dsg(B)}(V, V[n]) \cong k$ for $n = 0, 1$, $\Hom_{\Dsg(B)}(V, V[n]) = 0$ for all other $n \in \mathbb{Z}$, and $\pd_B V = \infty$.
\item Let $\Delta \colon B \to B$ be the $k$-linear map acting as the identity on the summand $A_\sigma \subset e_1 B e_2$ and as zero on the other three summands. Then $\Delta$ is a $k$-derivation of $B$, and the class $\tau := \Delta_V$ generates $\Ext^1_B(V, V)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Since the radical of $A$ is $A_{>0}$, a minimal graded free resolution $P \to k$ starts with $P^0 = A$, and each differential maps into the radical of the preceding term. By induction on $n$, every free generator of $P^{-n}$ has internal degree at least $n$. Moreover, the differential on $\Hom^\bullet_A(P, k)$ is zero. Because the differentials of $P$ have degree $0$, they commute with the rescaling isomorphisms $\varphi_P \colon P_\sigma \xrightarrow{\sim} P$, which lift $\varphi_k$. For a cochain $s \colon P^{-n} \to k$ dual to a free generator $p$ of internal degree $r$, the induced map $\Theta(s)$ makes the diagram
\[
\begin{tikzcd}[column sep=large]
P^{-n}_\sigma \arrow[r, "\varphi_{P^{-n}}", "\sim"'] \arrow[d, "s_\sigma"']
  & P^{-n} \arrow[d, "\Theta(s)"] \\
k_\sigma \arrow[r, "\varphi_k"', "\sim"]
  & k
\end{tikzcd}
\]
commute. Since $\varphi_{P^{-n}}^{-1}(p) = q^r p$, we obtain
\[
\Theta(s)(p) = (\varphi_k \circ s_\sigma \circ \varphi_{P^{-n}}^{-1})(p) = \varphi_k(s_\sigma(q^r p)) = q^r s(p).
\]
Applying Lemma~\ref{lem:wang} to $Z = V(\zeta)$ and $Z' = V(\zeta')$ and identifying $k_\sigma$ with $k$ via $\varphi_k$, we obtain the stated distinguished triangle. On the class of $s$, the map $\zeta' \Theta - \zeta$ acts by multiplication by $\zeta' q^r - \zeta$. Since $q$ has infinite order, for $\zeta' = \zeta = 1$ this scalar is zero if and only if $r = 0$. The resulting long exact sequence gives a one-dimensional cohomology in degree $0$ (from the kernel on $H^0$) and in degree $1$ (from the cokernel on $H^0$), and zero in all other degrees. For $\zeta' = \zeta q^m$ with $m > 0$, every scalar $\zeta(q^{m+r} - 1)$ is nonzero, thus $\RHom_B(V(\zeta), V(\zeta q^m)) \simeq 0$.

\smallskip
\noindent\textup{(2)} Fix a nonzero map $s_0 \colon k \to A$ spanning $\Hom_A(k, A) \cong A_\ell$, and identify $k_\sigma$ with $k$. Since $A$ is self-injective, both $A$ and $A_\sigma$ are injective right $A$-modules. Thus, in Lemma~\ref{lem:wang} for the targets $e_2 B = (0, A; 0, 0)$ and $e_1 B = (A, A \oplus A_\sigma; \incl_1, \incl_2)$, the complexes over $A$ are concentrated in degree $0$, and the middle maps are given by
\begin{align*}
e_2 B &\colon \quad 0 \longrightarrow k s_0, \\
e_1 B &\colon \quad k s_0 \longrightarrow k(s_0, 0) \oplus k(0, (s_0)_\sigma),
\qquad s_0 \longmapsto (-\zeta s_0, (s_0)_\sigma).
\end{align*}
Both maps are injective. Therefore, $\Ext^n_B(V(\zeta), B) = 0$ for all $n \neq 1$, and the cokernels give the two components $e_2 \Ext^1_B(V(\zeta), B)$ and $e_1 \Ext^1_B(V(\zeta), B)$, each one-dimensional. Since $A_{>0} A_\ell = 0$, the radical of the diagonal blocks acts as zero on both cokernels. Take $[s_0]$ and $[(s_0, 0)]$ as bases at vertices $2$ and $1$, respectively. Here $s_0$ on $k_\sigma$ denotes $s_0 \circ \varphi_k$, and $(s_0)_\sigma \colon k_\sigma \to A_\sigma$ has the same underlying $k$-linear map as $s_0$ since $\varphi_k$ is the identity on the underlying vector space. Left multiplication by $\mathsf{a}$ sends $[s_0]$ to $[(s_0, 0)]$. Left multiplication by $\mathsf{b}$ on $e_2 B$ is given at vertex $2$ by $A \to A \oplus A_\sigma$, $a \mapsto (0, \sigma(a))$, thus by $\sigma|_{A_\ell} = q^\ell \id_{A_\ell}$ and the cokernel relation we obtain
\[
\mathsf{b}[s_0]
= [(0, \sigma \circ s_0)]
= q^\ell [(0, (s_0)_\sigma)]
= \zeta q^\ell [(s_0, 0)].
\]
These agree precisely with the left $B$-action on $D V(\zeta q^\ell)$. Dualizing $V(\zeta)^* \simeq D V(\zeta q^\ell)[-1]$ gives $\nu V(\zeta) \cong V(\zeta q^\ell)[1]$ in $\Db(B)$.

\smallskip
\noindent\textup{(3)} By \textup{(1)} with $m = \ell > 0$ and \textup{(2)}, we have $\RHom_B(V(\zeta), \nu V(\zeta)) \simeq 0$. By Proposition~\ref{prop:isotropic-equiv}, $V(\zeta)$ is isotropic and the localization functor induces isomorphisms $\Ext^n_B(V, V) \xrightarrow{\sim} \Hom_{\Dsg(B)}(V, V[n])$ for all $n \in \mathbb{Z}$. In particular, $\End_{\Dsg(B)}(V) \cong k \neq 0$, thus $\pd_B V = \infty$.

\smallskip
\noindent\textup{(4)} Give $B$ a grading by placing $A_\sigma$ in degree $1$ and the other three summands in degree $0$. Since the product of any two elements of $e_1 B e_2$ is zero, this defines a $\mathbb{Z}$-grading on $B$, and $\Delta$ is its Euler derivation (multiplication by the degree). On the extension representing $\Delta_V$, the actions from vertex $1$ to vertex $2$ on $k \oplus k$ are given by
\[
(y, x) \cdot \mathsf{a} = (y, x),
\qquad
(y, x) \cdot \mathsf{b} = (y + x, x).
\]
A $B$-linear section of the projection onto $V$ would send $1 \in k$ to the same pair $(y, 1)$ at both vertices by the action of $\mathsf{a}$, thus $(y + 1, 1) = (y, 1)$ by the action of $\mathsf{b}$, which is a contradiction. Thus $\tau = \Delta_V \neq 0$, and \textup{(1)} implies that $\tau$ spans $\Ext^1_B(V, V)$.
\end{proof}

\begin{example}\label{ex:kronecker}
The assumption $A \neq k$ in Setup~\ref{setup:circle} is necessary for isotropy. For $A = k$ (so that $\ell = 0$ and $\sigma = \id_k$), the algebra $B := \mathrm{T}(k, \id_k)$ of Definition~\ref{def:mapping-torus} is the Kronecker algebra, and $V = (k, k; 1, 1)$ is a regular simple module. We still have $\Ext^*_B(V, V) \cong k \oplus k[-1]$, but $\pd_B V = 1$, $\nu V \cong V[1]$, $V \Lotimes_B V^* \xrightarrow{\sim} \RHom_B(V, V)$, and $V \cong 0$ in $\Dsg(B)$.

By contrast, for $A = k[x]/(x^2)$, the algebra $B = \mathrm{T}(A, q)$ is the $8$-dimensional path algebra of the quiver with relations (concatenating paths from left to right)
\[
\begin{tikzcd}[column sep=large]
1 \arrow[loop left, "x_1"] \arrow[r, shift left=0.8ex, "\mathsf{a}"] \arrow[r, shift right=0.8ex, "\mathsf{b}"']
  & 2 \arrow[loop right, "x_2"]
\end{tikzcd}
\qquad
x_1^2 = 0, \quad x_2^2 = 0, \quad x_1 \mathsf{a} = \mathsf{a} x_2, \quad \mathsf{b} x_2 = q x_1 \mathsf{b}.
\]
The module $V(\zeta)$ places a one-dimensional space $k$ at each of the vertices $1$ and $2$, with the loops $x_1$ and $x_2$ acting as $0$, $\mathsf{a}$ acting as $1$, and $\mathsf{b}$ acting as $\zeta$ (so that for $V = V(1)$, both $\mathsf{a}$ and $\mathsf{b}$ act as the identity). The minimal graded resolution $P$ of $k$ over $A$ has a single generator in internal degree $r = n$ in cohomological degree $-n$, thus $\Theta$ acts by $q^n$ on $\Ext^n_A(k, k)$. The socle degree $\ell = 1$ shifts the scalars $q^r - 1$ to $q^{r+1} - 1 \neq 0$, making $V$ isotropic.
\end{example}

\begin{definition}\label{def:alg-circle}
A pair $(B, V)$ consisting of an algebra $B$ and a module $V \in \modcat B$ is called an \emph{algebraic circle} if it satisfies the following conditions.
\begin{enumerate}[label=\textup{(C\arabic*)},ref=\textup{(C\arabic*)}]
\item\label{cond:C1} $\Ext^*_B(V, V) = k \oplus k\tau$ for a nonzero class $\tau \in \Ext^1_B(V, V)$.
\item\label{cond:C2} $V \in \Dbd(B)$.
\item\label{cond:C3} $V$ is isotropic.
\end{enumerate}
We say that $(B, V)$ is \emph{framed} if $\tau = \Delta_V$ for some $k$-derivation $\Delta \colon B \to B$.
\end{definition}

By Proposition~\ref{prop:alg-circle}, $(\mathrm{T}(A, q), V)$ is a framed algebraic circle with $\Ext^*_B(V, B) \cong k^2$ concentrated in degree $1$. Note that this uses only that $q$ has infinite order, with no assumption on $\chark k$.

\begin{remark}\label{rem:inflation-ext1}
One cannot eliminate a degree-$1$ class $\tau$ by inflating along a surjection of algebras $A' \to A$, because the induced map $\Ext^1_A(X, X') \to \Ext^1_{A'}(X, X')$ is always injective (an $A'$-linear splitting of an extension is automatically $A$-linear). In addition, forming external tensor products of algebraic circles retains degree-$1$ classes by the K\"unneth formula. For this reason, we first pass from degree $1$ to degree $3$ in Sections~\ref{sec:gluing} and~\ref{sec:join}.
\end{remark}

\begin{remark}\label{rem:circle-credit}
The algebra $\mathrm{T}(A, \sigma)$ is the triangular ring appearing in Ranicki's HNN construction \cite{Ran} for $\id_A$ and $\sigma$. For $\mathrm{T}(A, q)$ and $\zeta = 1$, compare also \cite[Lemma~2.6]{Chen}.
\end{remark}

\section{Cartesian gluing and Mayer--Vietoris}\label{sec:gluing}

Given continuous maps $X_1 \xleftarrow{f_1} X_0 \xrightarrow{f_2} X_2$ of topological spaces, their double mapping cylinder is the quotient space $X := (X_1 \sqcup (X_0 \times [0, 1]) \sqcup X_2) / ((x, 0) \sim f_1(x),\, (x, 1) \sim f_2(x))$. It is the homotopy pushout and gives the Mayer--Vietoris sequence
\[
\cdots \to H^n(X) \to H^n(X_1) \oplus H^n(X_2) \xrightarrow{\ f_1^* - f_2^*\ } H^n(X_0) \xrightarrow{\ \delta\ } H^{n+1}(X) \to \cdots
\]
\cite[Section~2.2]{Hat}. In this section, we develop the analogous gluing construction for finite-dimensional algebras and compute the resulting derived Hom complexes, regular duals, and pairing complexes controlling isotropy.

\begin{definition}\label{def:gluing}
Let $A_1, A_2, A_0$ be finite-dimensional $k$-algebras, let $W_i$ be a finite-dimensional $(A_i, A_0)$-bimodule for $i = 1, 2$, and put $\Phi_i := - \otimes_{A_i} W_i \colon \modcat A_i \to \modcat A_0$. Define the upper triangular matrix algebra
\[
\Gamma := \begin{pmatrix} A_1 & 0 & W_1 \\ 0 & A_2 & W_2 \\ 0 & 0 & A_0 \end{pmatrix},
\]
with standard diagonal idempotents $e_1, e_2, e_0$. We identify a right $\Gamma$-module with a tuple $Z = (U_1, U_2, U_0; \gamma_1, \gamma_2)$ consisting of $U_r \in \modcat A_r$ ($r = 1, 2, 0$) and $A_0$-linear maps $\gamma_i \colon \Phi_i U_i \to U_0$ ($i = 1, 2$). We say that $Z$ is \emph{cartesian} if both $\gamma_1$ and $\gamma_2$ are isomorphisms.

For $r \in \{1, 2, 0\}$, we denote by $i_r := - \otimes_{A_r} e_r \Gamma \colon \modcat A_r \to \modcat \Gamma$ the induction functor, explicitly
\[
i_1 U_1 = (U_1, 0, \Phi_1 U_1; \id, 0), \qquad i_2 U_2 = (0, U_2, \Phi_2 U_2; 0, \id), \qquad i_0 U_0 = (0, 0, U_0; 0, 0).
\]
\end{definition}

Every cartesian module admits a short resolution by induced modules.

\begin{lemma}[Cartesian presentation]\label{lem:cartesian-pres}
In the setting of Definition~\ref{def:gluing}, let $Z = (U_1, U_2, U_0; \gamma_1, \gamma_2)$ be a cartesian right $\Gamma$-module. Then there is a short exact sequence in $\modcat \Gamma$
\[
0 \to i_0 U_0 \xrightarrow{\ \iota_Z\ } i_1 U_1 \oplus i_2 U_2 \xrightarrow{\ \pi_Z\ } Z \to 0,
\]
where $\pi_Z$ is the identity at vertices $1$ and $2$, and at vertex $0$ the maps are given by $\iota_Z(x) := (\gamma_1^{-1}(x), -\gamma_2^{-1}(x))$ and $\pi_Z(y_1, y_2) := \gamma_1(y_1) + \gamma_2(y_2)$.
\end{lemma}

\begin{proof}
For each $j = 1, 2$, the map $i_j U_j \to Z$ given by $\id_{U_j}$ at vertex $j$ and $\gamma_j$ at vertex $0$ clearly commutes with the action of $W_j$, and their sum is $\pi_Z$. Moreover, a map out of $i_0 U_0$ is $\Gamma$-linear if its component at vertex $0$ is $A_0$-linear, thus $\iota_Z$ is $\Gamma$-linear. At vertices $1$ and $2$, the nonzero maps in the sequence are identity maps. At vertex $0$, since $\gamma_1$ and $\gamma_2$ are isomorphisms, we have a commutative diagram with vertical isomorphisms
\[
\begin{tikzcd}[column sep=huge]
0 \arrow[r] & U_0 \arrow[r, "{(\gamma_1^{-1}, -\gamma_2^{-1})}"] \arrow[d, equal]
  & \Phi_1 U_1 \oplus \Phi_2 U_2 \arrow[r, "{\gamma_1 + \gamma_2}"] \arrow[d, "\gamma_1 \oplus \gamma_2", "\wr"']
  & U_0 \arrow[r] \arrow[d, equal] & 0 \\
0 \arrow[r] & U_0 \arrow[r, "{(1, -1)}"']
  & U_0 \oplus U_0 \arrow[r, "{+}"']
  & U_0 \arrow[r] & 0
\end{tikzcd}
\]
where the bottom row is exact. Since exactness in $\modcat \Gamma$ is detected at the three vertices, the sequence is exact.
\end{proof}

When $W_1$ and $W_2$ are projective on the left, this presentation leads to a Mayer--Vietoris triangle.

\begin{theorem}[Mayer--Vietoris triangle]\label{thm:mv}
In the setting of Definition~\ref{def:gluing}, assume that $W_i$ is projective as a left $A_i$-module for $i = 1, 2$. Let $Z = (U_1, U_2, U_0; \gamma_1, \gamma_2)$ be a cartesian right $\Gamma$-module, and let $Z' = (U_1', U_2', U_0'; \gamma_1', \gamma_2')$ be any right $\Gamma$-module. Then there is a distinguished triangle in $\Dcat(\Mod k)$
\begin{multline*}
\RHom_\Gamma(Z, Z') \longrightarrow \RHom_{A_1}(U_1, U_1') \oplus \RHom_{A_2}(U_2, U_2') \\
\xrightarrow{\ \psi_1 - \psi_2\ } \RHom_{A_0}(U_0, U_0') \xrightarrow{\ \delta\ } \RHom_\Gamma(Z, Z')[1],
\end{multline*}
where in degree $n$ the map $\psi_i$ is given by $\psi_i(s) = \gamma_i'[n] \circ \Phi_i(s) \circ \gamma_i^{-1}$ for $i = 1, 2$.
\end{theorem}

\begin{proof}
For each $r \in \{0, 1, 2\}$, the bimodule $e_r \Gamma$ is projective as a left $A_r$-module by assumption and projective as a right $\Gamma$-module as a direct summand of $\Gamma$. Thus $i_r$ is exact and preserves projectives, giving a derived adjunction isomorphism $\RHom_\Gamma(i_r K, Z') \simeq \RHom_{A_r}(K, Z' e_r)$ for every $K \in \Db(A_r)$. Applying $\RHom_\Gamma(-, Z')$ to the short exact sequence of Lemma~\ref{lem:cartesian-pres}, we obtain the terms of the distinguished triangle. To identify the middle map, note that the diagram
\[
\begin{tikzcd}[column sep=huge]
\RHom_\Gamma(i_1 U_1 \oplus i_2 U_2, Z') \arrow[r, "\iota_Z^*"] \arrow[d, "\wr"']
  & \RHom_\Gamma(i_0 U_0, Z') \arrow[d, "\wr"] \\
\RHom_{A_1}(U_1, U_1') \oplus \RHom_{A_2}(U_2, U_2') \arrow[r, "\psi_1 - \psi_2"']
  & \RHom_{A_0}(U_0, U_0')
\end{tikzcd}
\]
commutes. Indeed, for $j \in \{1, 2\}$, the adjoint of a morphism $s \colon U_j \to U_j'[n]$ is the composition of $i_j(s)$ with the shifted counit $i_j U_j'[n] \to Z'[n]$. Since $\Phi_j$ is exact, its component at vertex $0$ is $\gamma_j'[n] \circ \Phi_j(s)$. Precomposing with $\iota_Z = (\gamma_1^{-1}, -\gamma_2^{-1})$ gives $\psi_1 - \psi_2$.
\end{proof}

Next, we compute the regular dual $Z^*$ and the derived tensor product $Z \Lotimes_\Gamma Z^*$.

\begin{proposition}\label{prop:gluing-dual}
Under the hypotheses of Theorem~\ref{thm:mv}, let $Z = (U_1, U_2, U_0; \gamma_1, \gamma_2)$ be a cartesian right $\Gamma$-module. Then for $i = 1, 2$ there is a distinguished triangle in $\Dcat(\Mod A_i^{\op})$
\[
e_i Z^* \to U_i^* \to \RHom_{A_0}(U_0, W_i) \to e_i Z^*[1],
\]
where the second map is induced by $s \mapsto \Phi_i(s) \circ \gamma_i^{-1}$, and in $\Dcat(\Mod A_0^{\op})$ we have $e_0 Z^* \simeq U_0^*[-1]$. Moreover, there is a distinguished triangle in $\Dcat(\Mod k)$
\[
U_0 \Lotimes_{A_0} e_0 Z^* \to \bigl(U_1 \Lotimes_{A_1} e_1 Z^*\bigr) \oplus \bigl(U_2 \Lotimes_{A_2} e_2 Z^*\bigr) \to Z \Lotimes_\Gamma Z^* \to \bigl(U_0 \Lotimes_{A_0} e_0 Z^*\bigr)[1].
\]
In particular, if $U_r \Lotimes_{A_r} e_r Z^* \simeq 0$ for all $r \in \{0, 1, 2\}$, then $Z$ is isotropic.
\end{proposition}

\begin{proof}
For each $r \in \{0, 1, 2\}$, we have $e_r Z^* \simeq \RHom_\Gamma(Z, e_r \Gamma)$. Taking $Z' = e_r \Gamma$ in Theorem~\ref{thm:mv}, the adjunction isomorphisms are left $A_r$-linear (as seen by computing $\Hom$ out of projective resolutions with the left $A_r$-action on the target). For $Z' = e_0 \Gamma$, the components at vertices $1$ and $2$ are zero, giving a distinguished triangle $e_0 Z^* \to 0 \to U_0^* \to e_0 Z^*[1]$, hence $e_0 Z^* \simeq U_0^*[-1]$. For $Z' = e_i \Gamma$ ($i = 1, 2$), the only nonzero outer component is $A_i$, and its structure map at vertex $0$ is the canonical identification $\Phi_i A_i \cong W_i$. Thus the triangle of Theorem~\ref{thm:mv} reduces to the stated distinguished triangle, with a minus sign on the second map for $i = 2$ that we absorb by negating the target.

Next, apply $- \Lotimes_\Gamma Z^*$ to the short exact sequence of Lemma~\ref{lem:cartesian-pres}. For any $K \in \modcat A_r$ with a projective resolution $P \to K$, the induced complex $P \otimes_{A_r} e_r \Gamma$ is a projective resolution of $i_r K$, thus
\[
(i_r K) \Lotimes_\Gamma Z^* \simeq (P \otimes_{A_r} e_r \Gamma) \otimes_\Gamma Z^* \cong P \otimes_{A_r} e_r Z^* \simeq K \Lotimes_{A_r} e_r Z^*.
\]
This gives the desired distinguished triangle. If all three vertex terms are acyclic, then so is $Z \Lotimes_\Gamma Z^*$, hence $Z$ is isotropic.
\end{proof}

The simplest example illustrates how gluing shifts self-extensions by one degree.

\begin{example}\label{ex:two-points}
To glue two points along two points, take $A_1 = A_2 = k$, $A_0 = k \times k$, and $W_1 = W_2 = k \times k$, with the cartesian module $Z = (k, k, k \times k; \id, \id)$. Then $\psi_1 - \psi_2$ on $H^0$ is $(a, b) \mapsto (a - b, a - b)$, which has kernel $k(1, 1)$ and cokernel spanned by $(0, 1)$, and all higher $\Ext$ groups over $A_r$ are zero. By Theorem~\ref{thm:mv}, we have $\Ext^*_\Gamma(Z, Z) \cong k \oplus k[-1]$ with degree-$1$ generator $\delta(0, 1)$, matching $H^*(S^1)$. Since $\Gamma$ is hereditary, $Z$ is perfect.
\end{example}

We remark on the connection with Section~\ref{sec:circle} and with earlier Mayer--Vietoris sequences.

\begin{remark}\label{rem:gluing-remarks}
Lemma~\ref{lem:wang} is the same mechanism for the two-block mapping torus, with overlap $U_\sigma$, a single piece $U$, and difference of restrictions $\zeta' \Theta - \zeta$. For related Mayer--Vietoris exact sequences of triangular matrix algebras and relative bimodules, we refer the reader to \cite[Theorem~1.1]{Ben04}, \cite[Theorem~1]{Ben08}, and \cite[Lemma~2.5, Proposition~2.12]{Cib}.
\end{remark}

\section{The join and its Hochschild class}\label{sec:join}

In topology, the join $X_1 * X_2$ of two spaces is the double mapping cylinder of the projections $X_1 \leftarrow X_1 \times X_2 \to X_2$. In particular, $S^1 * S^1$ is the double mapping cylinder of $S^1 \leftarrow S^1 \times S^1 \to S^1$, which is homeomorphic to $S^3 = (S^1 \times D^2) \cup (D^2 \times S^1)$. The two coordinate cohomology classes of the torus extend to opposite sides, and $\delta(\tau_1 \times \tau_2)$ generates $H^3(S^3)$. In this section, we specialize Section~\ref{sec:gluing} to define the join of two pairs $(B_1, V_1)$ and $(B_2, V_2)$, and we construct an explicit Hochschild $3$-cocycle realizing the degree-$3$ class.

\begin{definition}\label{def:join}
For $i = 1, 2$, let $B_i$ be a finite-dimensional $k$-algebra and let $V_i \in \modcat B_i$ be a nonzero module. We define the \emph{join algebra} $B_1 \star B_2$ to be the glued algebra $\Gamma$ of Definition~\ref{def:gluing} with
\[
A_1 := B_1, \qquad A_2 := B_2, \qquad A_0 := B_1 \otimes B_2, \qquad W_1 := B_1 \otimes V_2, \qquad W_2 := V_1 \otimes B_2,
\]
where $B_1$ acts on the left and right of $W_1$ on the first factor and $B_2$ acts on the right on the second factor, and symmetrically $B_2$ acts on the left and right of $W_2$ on the second factor and $B_1$ acts on the right on the first factor. Since $\Phi_1 V_1 = V_1 \otimes V_2 = \Phi_2 V_2$, we define the \emph{join module} to be the cartesian right $(B_1 \star B_2)$-module
\[
V_1 \star V_2 := (V_1, V_2, V_1 \otimes V_2; \id, \id).
\]
\end{definition}

Note that $W_i$ is free as a left $B_i$-module of rank $\dim_k V_{3-i}$, thus Lemma~\ref{lem:cartesian-pres}, Theorem~\ref{thm:mv}, and Proposition~\ref{prop:gluing-dual} apply to $B_1 \star B_2$. Putting $\rho_i := \dim_k B_i$ and $v_i := \dim_k V_i$, we have
\begin{equation}\label{eq:join-dims}
\dim_k(B_1 \star B_2) = \rho_1 + \rho_2 + \rho_1 \rho_2 + \rho_1 v_2 + v_1 \rho_2,
\qquad
\dim_k(V_1 \star V_2) = v_1 + v_2 + v_1 v_2.
\end{equation}
\begin{remark}\label{rem:join-one-point}
Equivalently, put $B_i^+ := \bigl(\begin{smallmatrix} k & V_i \\ 0 & B_i \end{smallmatrix}\bigr)$ with diagonal idempotents $f_i, g_i$ in this order (the one-point extension adjoining a cone point), and put $B^+ := B_1^+ \otimes B_2^+$. With respect to the complete set of orthogonal idempotents $f := f_1 \otimes f_2$, $e_1 := g_1 \otimes f_2$, $e_2 := f_1 \otimes g_2$, and $e_0 := g_1 \otimes g_2$, we have
\[
B^+ \cong
\begin{pmatrix}
k & V_1 & V_2 & V_1 \otimes V_2 \\
0 & B_1 & 0 & B_1 \otimes V_2 \\
0 & 0 & B_2 & V_1 \otimes B_2 \\
0 & 0 & 0 & B_1 \otimes B_2
\end{pmatrix},
\qquad
(1 - f) B^+ (1 - f) \cong B_1 \star B_2.
\]
Since $f B^+ / f B^+ (1 - f) \cong k$ is simple and the two multiplication maps
\[
V_1 \otimes_{B_1} (B_1 \otimes V_2) \longrightarrow V_1 \otimes V_2,
\qquad
V_2 \otimes_{B_2} (V_1 \otimes B_2) \longrightarrow V_1 \otimes V_2
\]
are the canonical isomorphisms, we obtain $\operatorname{rad}(f B^+) = f B^+ (1 - f) \cong V_1 \star V_2$ as right $(B_1 \star B_2)$-modules.
\end{remark}

\begin{proposition}\label{prop:join-formulas}
Let $(B_1, V_1)$ and $(B_2, V_2)$ be as in Definition~\ref{def:join}, and put $\Gamma := B_1 \star B_2$ and $X := V_1 \star V_2$. For $i = 1, 2$, put $E_i := \Ext^*_{B_i}(V_i, V_i)$, $\bar{E}_i := E_i / k \cdot 1$, and $C_i := \cone\bigl(k \to \REnd_{B_i}(V_i)\bigr)$, where $k \to \REnd_{B_i}(V_i)$ sends $1$ to $\id_{V_i}$. Then the following hold.
\begin{enumerate}
\item In the Mayer--Vietoris triangle of Theorem~\ref{thm:mv} for $Z = Z' = X$, the difference map on cohomology is $E_1 \oplus E_2 \to E_1 \otimes E_2$, $(s, t) \mapsto s \otimes 1 - 1 \otimes t$, with kernel $k(1, 1)$ and cokernel $\bar{E}_1 \otimes \bar{E}_2$. In particular, the connecting map $\delta$ induces a graded $k$-linear isomorphism
\[
(\bar{E}_1 \otimes \bar{E}_2)[-1] \xrightarrow{\ \sim\ } \Ext^*_\Gamma(X, X) / k \cdot 1.
\]
\item In the derived categories of left modules, we have
\[
e_0 X^* \simeq (V_1^* \otimes V_2^*)[-1],
\qquad
e_1 X^* \simeq (V_1^* \otimes C_2)[-1],
\qquad
e_2 X^* \simeq (C_1 \otimes V_2^*)[-1].
\]
In particular, if $V_i \in \Dbd(B_i)$ and $E_i$ is finite-dimensional for $i = 1, 2$, then $X \in \Dbd(\Gamma)$.
\item The three vertex complexes $U_r \Lotimes_{A_r} e_r X^*$ \textup{(}$r = 0, 1, 2$\textup{)} of Proposition~\ref{prop:gluing-dual} are isomorphic to
\[
\bigl((V_1 \Lotimes_{B_1} V_1^*) \otimes (V_2 \Lotimes_{B_2} V_2^*)\bigr)[-1],
\quad
\bigl((V_1 \Lotimes_{B_1} V_1^*) \otimes C_2\bigr)[-1],
\quad
\bigl(C_1 \otimes (V_2 \Lotimes_{B_2} V_2^*)\bigr)[-1],
\]
respectively. In particular, if both $V_1$ and $V_2$ are isotropic, then $X$ is isotropic.
\end{enumerate}
\end{proposition}

\begin{proof}
For $i = 1, 2$, take a resolution $P_i \to V_i$ in nonpositive degrees by finitely generated projective right $B_i$-modules. Then $P_1 \otimes P_2$ resolves $U_0 = V_1 \otimes V_2$ over $A_0 = B_1 \otimes B_2$. For any right $B_i$-modules $K_i$ ($i = 1, 2$), the external product induces an isomorphism of complexes
\[
\Hom^\bullet_{B_1}(P_1, K_1) \otimes \Hom^\bullet_{B_2}(P_2, K_2)
\xrightarrow{\ \sim\ }
\Hom^\bullet_{A_0}(P_1 \otimes P_2, K_1 \otimes K_2),
\]
because the termwise maps are isomorphisms by finite projectivity of the terms of $P_i$, and only finitely many bidegrees contribute to each total degree.

\smallskip
\noindent\textup{(1)} Taking $(K_1, K_2) = (V_1, V_2)$ gives $\REnd_{A_0}(U_0) \simeq \REnd_{B_1}(V_1) \otimes \REnd_{B_2}(V_2)$. Since $\Phi_1$ and $\Phi_2$ tensor a morphism with the identity on the other factor, Theorem~\ref{thm:mv} and the K\"unneth formula show that the difference map on cohomology is $E_1 \oplus E_2 \to E_1 \otimes E_2$, $(s, t) \mapsto s \otimes 1 - 1 \otimes t$. Splitting off $k \cdot 1$ in each $E_i$, we see that the two images intersect in $k(1 \otimes 1)$ and that their sum has cokernel $\bar{E}_1 \otimes \bar{E}_2$, thus the difference map has kernel $k(1, 1)$ and cokernel $\bar{E}_1 \otimes \bar{E}_2$. By exactness of the Mayer--Vietoris sequence, we obtain a short exact sequence
\[
0 \longrightarrow (\bar{E}_1 \otimes \bar{E}_2)[-1] \xrightarrow{\ \delta\ } \Ext^*_\Gamma(X, X) \longrightarrow k(1, 1) \longrightarrow 0.
\]
Since $\id_X$ maps to $(1, 1)$, the connecting map $\delta$ induces the claimed isomorphism $(\bar{E}_1 \otimes \bar{E}_2)[-1] \xrightarrow{\sim} \Ext^*_\Gamma(X, X) / k \cdot 1$.

\smallskip
\noindent\textup{(2)} Taking $(K_1, K_2) = (B_1, B_2)$ gives $U_0^* \simeq V_1^* \otimes V_2^*$, hence $e_0 X^* \simeq (V_1^* \otimes V_2^*)[-1]$ by Proposition~\ref{prop:gluing-dual}. For the two mixed choices $(B_1, V_2)$ and $(V_1, B_2)$, the maps in Proposition~\ref{prop:gluing-dual} become
\[
V_1^* \xrightarrow{\ \id \otimes u_2\ } V_1^* \otimes \REnd_{B_2}(V_2),
\qquad
V_2^* \xrightarrow{\ u_1 \otimes \id\ } \REnd_{B_1}(V_1) \otimes V_2^*,
\]
where $u_i \colon k \to \REnd_{B_i}(V_i)$ is the unit map sending $1$ to $\id_{V_i}$. Comparing the resulting distinguished triangles $e_1 X^* \to V_1^* \to V_1^* \otimes \REnd_{B_2}(V_2) \to e_1 X^*[1]$ and $e_2 X^* \to V_2^* \to \REnd_{B_1}(V_1) \otimes V_2^* \to e_2 X^*[1]$ with the rotations of the defining cone triangles for $C_2$ and $C_1$ gives the formulas for $e_1 X^*$ and $e_2 X^*$. Since $H^*(C_i) \cong \bar{E}_i$ and $e_0 + e_1 + e_2 = 1$, it follows that $X \in \Dbd(\Gamma)$ if both $V_i \in \Dbd(B_i)$ and $E_i$ are finite-dimensional.

\smallskip
\noindent\textup{(3)} Tensor the three formulas in \textup{(2)} with $P_1 \otimes P_2$, $P_1$, and $P_2$ over $A_0$, $B_1$, and $B_2$, respectively. In the first formula, for example, the Koszul interchange gives an isomorphism of complexes
\[
(P_1 \otimes P_2) \otimes_{A_0} (V_1^* \otimes V_2^*)
\cong (P_1 \otimes_{B_1} V_1^*) \otimes (P_2 \otimes_{B_2} V_2^*),
\]
using direct-sum totalizations even when $V_i^*$ is unbounded. In the other two cases, the factor $C_i$ is unaffected by the tensor product over $B_{3-i}$. Restoring the shifts $[-1]$, we obtain the three vertex terms, and the last claim follows from Proposition~\ref{prop:gluing-dual}.
\end{proof}

By Proposition~\ref{prop:join-formulas}, the join of two algebraic circles has self-extensions concentrated in degrees $0$ and $3$, belongs to $\Dbd$, and is isotropic. To formulate the framing condition for the degree-$3$ class, we recall the Hochschild coboundary and the characteristic action. For an algebra $\Gamma$, we put $\Gamma^e := \Gamma^{\op} \otimes \Gamma$. For a $\Gamma$-bimodule $W$, we denote by $\HH^n(\Gamma, W) := \Ext^n_{\Gamma^e}(\Gamma, W)$ the $n$-th Hochschild cohomology of $\Gamma$ with coefficients in $W$. For a normalized Hochschild $n$-cochain $f \colon \Gamma^{\otimes n} \to W$, its Hochschild coboundary $\dH f \colon \Gamma^{\otimes (n+1)} \to W$ is given by
\begin{align*}
(\dH f)(a_0, \dots, a_n)
&= a_0 f(a_1, \dots, a_n)
+ \sum_{i=1}^{n} (-1)^i f(a_0, \dots, a_{i-1} a_i, \dots, a_n) \\
&\quad + (-1)^{n+1} f(a_0, \dots, a_{n-1}) a_n.
\end{align*}
For $\eta \in \HH^n(\Gamma, \Gamma)$ and $X \in \modcat \Gamma$, viewing $\eta$ as a morphism $\Gamma \to \Gamma[n]$ in $\Dcat(\Mod \Gamma^e)$, the \emph{characteristic action} \cite{BG} gives the class $\eta_X := X \Lotimes_\Gamma \eta \in \Ext^n_\Gamma(X, X)$. When $\eta$ is represented by a normalized Hochschild $n$-cocycle $\Gamma^{\otimes n} \to \Gamma$, the class $\eta_X$ is represented on the normalized bar resolution of $X$ by $(x; t_1, \dots, t_n) \mapsto x \cdot \eta(t_1, \dots, t_n)$, extending the notation $\Delta_V$ for $n = 1$ in Section~\ref{sec:circle}.

\begin{definition}\label{def:alg-three-sphere}
A pair $(\Gamma, X)$ consisting of an algebra $\Gamma$ and a module $X \in \modcat \Gamma$ is called an \emph{algebraic $3$-sphere} if it satisfies the following conditions.
\begin{enumerate}[label=\textup{(S\arabic*)},ref=\textup{(S\arabic*)}]
\item\label{cond:S1} $\Ext^*_\Gamma(X, X) = k \oplus kc$ for a nonzero class $c \in \Ext^3_\Gamma(X, X)$.
\item\label{cond:S2} $X \in \Dbd(\Gamma)$.
\item\label{cond:S3} $X$ is isotropic.
\end{enumerate}
We say that $(\Gamma, X)$ is \emph{framed} by $\eta \in \HH^3(\Gamma, \Gamma)$ if in addition the following holds.
\begin{enumerate}[label=\textup{(S\arabic*)},ref=\textup{(S\arabic*)}]
\setcounter{enumi}{3}
\item\label{cond:S4} $\eta_X = c \neq 0$.
\end{enumerate}
\end{definition}

The next proposition lifts $\delta(\tau_1 \otimes \tau_2)$ to $\HH^3(\Gamma, \Gamma)$. When both circles are framed by derivations $\Delta_1, \Delta_2$, the cocycle is simply a cup product $-\dot{p}_2 \smile \omega \smile \dot{p}_0$ of three derivations into the $\Gamma$-bimodules $B_2$, $W_2$, and $A_0$. When only the second circle is framed, we replace the right factor by a module $1$-cocycle for $\tau_1$.

\begin{proposition}\label{prop:hh-lift}
Let $(B_1, V_1)$ and $(B_2, V_2)$ satisfy \ref{cond:C1} with degree-$1$ generators $\tau_1$ and $\tau_2$, and suppose that $\tau_2 = (\Delta_2)_{V_2}$ for a $k$-derivation $\Delta_2$ of $B_2$. Put $\Gamma := B_1 \star B_2$ and $X := V_1 \star V_2$. Let $p_2 \colon \Gamma \to B_2$ and $p_0 \colon \Gamma \to A_0 = B_1 \otimes B_2$ be the diagonal algebra projections, and let $\omega \colon \Gamma \to W_2 = V_1 \otimes B_2$ be the projection onto the $(2, 0)$-block (which is a derivation in the sense that $\omega(st) = p_2(s)\omega(t) + \omega(s)p_0(t)$). Put $\dot{p}_2 := \Delta_2 \circ p_2 \colon \Gamma \to B_2$.
\begin{enumerate}
\item If $\tau_1 = (\Delta_1)_{V_1}$ for a $k$-derivation $\Delta_1$ of $B_1$, put $\dot{p}_0 := (\Delta_1 \otimes \id_{B_2}) \circ p_0 \colon \Gamma \to A_0$. Then the triple cup product of derivations $\eta := -\dot{p}_2 \smile \omega \smile \dot{p}_0 \colon \Gamma^{\otimes 3} \to W_2 \subset \Gamma$, given by
\[
\eta(s, t, h) := -\dot{p}_2(s)\,\omega(t)\,\dot{p}_0(h),
\]
is a normalized Hochschild $3$-cocycle on $\Gamma$ satisfying $\eta_X = \pm \delta(\tau_1 \otimes \tau_2) \neq 0$ in $\Ext^3_\Gamma(X, X)$.
\item More generally, take any normalized module $1$-cocycle $\xi \colon V_1 \otimes B_1 \to V_1$ representing $\tau_1$, and define a $k$-bilinear map $\diamond \colon W_2 \times A_0 \to W_2$ by $(u \otimes b) \diamond (a \otimes b') := \xi(u, a) \otimes bb'$. Then the $k$-trilinear map $\eta \colon \Gamma^{\otimes 3} \to W_2 \subset \Gamma$ given by
\[
\eta(s, t, h) := -\dot{p}_2(s) \cdot \bigl(\omega(t) \diamond p_0(h)\bigr)
\]
is a normalized Hochschild $3$-cocycle on $\Gamma$ satisfying $\eta_X = \pm \delta(\tau_1 \otimes \tau_2) \neq 0$. Taking $\xi(u, a) := u \Delta_1(a)$ gives \textup{(1)}.
\end{enumerate}
\end{proposition}

\begin{proof}
Note first that \textup{(1)} is the special case of \textup{(2)} with $\xi(u, a) := u \Delta_1(a)$, since then $(-) \diamond r$ is right multiplication by $(\Delta_1 \otimes \id_{B_2})(r)$, and in that case $\eta$ is a cocycle directly as a cup product of three normalized derivations. For general $\xi$, put $s_i := p_i(s)$ ($i = 0, 2$). The module $1$-cocycle equation $\xi(u, aa') = \xi(ua, a') + \xi(u, a)a'$ implies that for all $w' \in W_2$, $r, r' \in A_0$, and $d \in B_2$,
\[
w' \diamond (rr') = (w' r) \diamond r' + (w' \diamond r) r',
\qquad
(dw') \diamond r = d (w' \diamond r).
\]
Put $K(s, t) := \omega(s) \diamond t_0$. Using $\omega(st) = s_2 \omega(t) + \omega(s) t_0$ and the identities above, we compute
\begin{align*}
(\dH K)(s, t, h)
&= s_2 K(t, h) - K(st, h) + K(s, th) - K(s, t) h_0 \\
&= -(\omega(s) t_0) \diamond h_0 + \omega(s) \diamond (t_0 h_0) - (\omega(s) \diamond t_0) h_0 = 0.
\end{align*}
Thus $K$ is a Hochschild $2$-cocycle with values in $W_2$. Since $\dot{p}_2$ is a derivation with values in $B_2$, the product $\eta = -\dot{p}_2 \smile K$ is a Hochschild $3$-cocycle, and it is normalized since $\Delta_2(1) = 0$, $\omega(1) = 0$, and $\xi(u, 1) = 0$.

Next, we compute $\eta_X$ up to sign using the normalized module bar coboundary $d$ with first face positive (with this convention, a derivation $\Delta$ represents $\Delta_V$ up to sign by the bar $1$-cocycle $(x, a) \mapsto x \Delta(a)$, and $\eta_X$ is represented by $(x; s, t, h) \mapsto x \cdot \eta(s, t, h)$). Put $U_0 := V_1 \otimes V_2$, and extend $\diamond$ to $U_0 \times A_0 \to U_0$ by $(u \otimes y) \diamond (a \otimes b) := \xi(u, a) \otimes yb$. This satisfies the same product rule and commutes with the right action $y(u \otimes b) = u \otimes yb$ of $W_2$ on $V_2$. Put $\Delta_0 := \id_{B_1} \otimes \Delta_2$ on $A_0$ and $\Delta_W := \id_{V_1} \otimes \Delta_2$ on $W_2$. For $x = (y, m) \in i_2 V_2$ (with $y \in V_2$ and $m \in U_0$) and $s, t \in \Gamma$, put
\[
f(x; s) := y\,\Delta_W(\omega(s)) + m\,\Delta_0(s_0),
\qquad
H(x; s, t) := f(x; s) \diamond t_0 \in U_0 \subset X.
\]
Since $xs = (y s_2, y\omega(s) + m s_0)$, expanding $\Delta_W(\omega(st))$ and $\Delta_0(s_0 t_0)$ gives
\[
f(x; st) = f(xs; t) + f(x; s) t_0 + y\,\Delta_2(s_2)\,\omega(t).
\]
Using the product rule for $\diamond$, the bar coboundary of $H$ satisfies
\begin{align*}
(dH)(x; s, t, h)
&= H(xs; t, h) - H(x; st, h) + H(x; s, th) - H(x; s, t) h \\
&= \bigl(f(xs; t) - f(x; st) + f(x; s) t_0\bigr) \diamond h_0 \\
&= -y\,\Delta_2(s_2)\,\bigl(\omega(t) \diamond h_0\bigr).
\end{align*}
This coincides with the action of $\eta(s, t, h)$ on the image of $x$ in $X$. Since the action of $\eta$ is zero on $i_1 V_1$, we obtain $d(0, H) = \pi_X^*(\eta_X)$. Moreover, $\iota_X^*(0, H) = -c'$, where $c'$ is the $2$-cochain on $i_0 U_0$ defined by $c'(m; s, t) := (m\,\Delta_0(s_0)) \diamond t_0$. Denote by $C^n(W)$ the space of degree-$n$ normalized module bar cochains from a right $\Gamma$-module $W$ to $X$. Since the short exact sequence of Lemma~\ref{lem:cartesian-pres} splits over $k$, we obtain a commutative diagram with exact rows
\[
\begin{tikzcd}[column sep=large]
0 \arrow[r] & C^2(X) \arrow[r, "\pi_X^*"] \arrow[d, "d"']
  & C^2(i_1 V_1 \oplus i_2 V_2) \arrow[r, "\iota_X^*"] \arrow[d, "d"']
  & C^2(i_0 U_0) \arrow[r] \arrow[d, "d"] & 0 \\
0 \arrow[r] & C^3(X) \arrow[r, "\pi_X^*"']
  & C^3(i_1 V_1 \oplus i_2 V_2) \arrow[r, "\iota_X^*"']
  & C^3(i_0 U_0) \arrow[r] & 0
\end{tikzcd}
\]
Thus $d(-c') = \iota_X^*(d(0, H)) = \iota_X^*(\pi_X^*(\eta_X)) = 0$. Therefore, $c'$ is a cocycle, and the connecting map sends $-[c']$ to the class of $\eta_X$.

Since the normalized bar resolutions of the short exact sequence in Lemma~\ref{lem:cartesian-pres} form a degreewise split exact sequence of projective resolutions, the connecting map above agrees up to sign with $\delta$ in Theorem~\ref{thm:mv} under adjunction. Because $1_{A_0} = e_0 \neq 1_\Gamma$, we pass to unnormalized module bar resolutions $B^{\mathrm{u}}_\bullet(-, -)$ and pull $c'$ back along the normalization projection, which gives the same formula since $\Delta_0(1_{A_0}) = 0$ and $m \diamond 1_{A_0} = 0$. The comparison map
\[
B^{\mathrm{u}}_\bullet(U_0, A_0) \otimes_{A_0} e_0 \Gamma
\longrightarrow B^{\mathrm{u}}_\bullet(i_0 U_0, \Gamma),
\qquad
m[a_1 \mid \cdots \mid a_n] \otimes r
\longmapsto m[a_1 \mid \cdots \mid a_n] r
\]
commutes with every face by the multiplication in $e_0 \Gamma e_0$ and the module actions, and lifts $\id_{i_0 U_0}$ since both augmentations give $mr$. Thus the adjoint cochain is given by $c'(m; a_1, a_2) e_0 = c'(m; a_1, a_2)$ for $a_1, a_2 \in A_0$. The signed shuffle map from the tensor product of the two module bar resolutions $B^{\mathrm{u}}_\bullet(V_1, B_1)$ and $B^{\mathrm{u}}_\bullet(V_2, B_2)$ to $B^{\mathrm{u}}_\bullet(U_0, A_0)$ lifts $\id_{U_0}$, since the mixed faces cancel in pairs and the remaining faces give the tensor-product differential. Pulling $c'$ back along this shuffle map gives zero in bidegrees $(2, 0)$ and $(0, 2)$, and in bidegree $(1, 1)$ we obtain
\[
c'(u \otimes y; a \otimes 1, 1 \otimes b) - c'(u \otimes y; 1 \otimes b, a \otimes 1)
= -\xi(u, a) \otimes y\,\Delta_2(b).
\]
Thus $[c']$ represents $\tau_1 \otimes \tau_2$ up to sign. Since $\delta$ is injective in degree $2$ by Proposition~\ref{prop:join-formulas}\textup{(1)}, we obtain $\eta_X = \pm \delta(\tau_1 \otimes \tau_2) \neq 0$.
\end{proof}

Combining Propositions~\ref{prop:join-formulas} and~\ref{prop:hh-lift} immediately gives the construction of a framed algebraic $3$-sphere from two circles.

\begin{theorem}\label{thm:join}
Let $(B_1, V_1)$ and $(B_2, V_2)$ be algebraic circles, at least one of which is framed. Put $\Gamma := B_1 \star B_2$ and $X := V_1 \star V_2$. Then $(\Gamma, X)$ is an algebraic $3$-sphere framed by the class of $\eta \in \HH^3(\Gamma, \Gamma)$ from Proposition~\ref{prop:hh-lift} (exchanging the two factors if only $(B_1, V_1)$ is framed), with $c := \eta_X$. Moreover, if $\Ext^*_{B_i}(V_i, B_i)$ is concentrated in degree $1$ of dimension $n_i$ for $i = 1, 2$, then $\Ext^*_\Gamma(X, \Gamma)$ is concentrated in degree $3$ of dimension $n_1 n_2 + n_1 + n_2$.
\end{theorem}

\begin{proof}
Exchanging vertices $1$ and $2$ and flipping the tensor factors at vertex $0$ identifies $B_1 \star B_2$ with $B_2 \star B_1$. Thus we may assume that $(B_2, V_2)$ is framed. Since each $\bar{E}_i$ is one-dimensional in degree $1$, Proposition~\ref{prop:join-formulas}\textup{(1)} implies that $\Ext^*_\Gamma(X, X)$ is spanned by $\id_X$ and a single nonzero class in degree $3$, giving \ref{cond:S1}. By Proposition~\ref{prop:hh-lift}, this class is spanned by $c := \eta_X$, giving \ref{cond:S4}. Conditions \ref{cond:S2} and \ref{cond:S3} follow immediately from Proposition~\ref{prop:join-formulas}\textup{(2)} and \textup{(3)}.

Finally, if each $\Ext^*_{B_i}(V_i, B_i)$ is concentrated in degree $1$ of dimension $n_i$, then Proposition~\ref{prop:join-formulas}\textup{(2)} and the K\"unneth formula show that $e_0 X^*$, $e_1 X^*$, and $e_2 X^*$ are concentrated in degree $3$ of dimensions $n_1 n_2$, $n_1$, and $n_2$, respectively. Since $X^* = e_0 X^* \oplus e_1 X^* \oplus e_2 X^*$ as complexes of $k$-vector spaces, it follows that $\Ext^*_\Gamma(X, \Gamma)$ is concentrated in degree $3$ of dimension $n_1 n_2 + n_1 + n_2$.
\end{proof}

We close this section with a brief remark on related Hochschild cohomology computations.

\begin{remark}\label{rem:join-credit}
For Hochschild cohomology sequences of general triangular matrix algebras, we refer the reader to \cite[Proposition~4.1, Theorem~4.5]{Cib}, \cite[Proposition~2.5]{MP}, and \cite[Theorem~2.2, Theorem~6.4]{CMRS}. A degree-$3$ Hochschild class acting on a simple module also occurs in \cite[Lemma~4.4]{OAR}.
\end{remark}

\section{From the based path fibration to an ordinary algebra}\label{sec:dg}

Recall that for a pointed topological space $(X, x_0)$, the based path space $PX$ consists of all continuous paths $[0, 1] \to X$ starting at $x_0$, and the based path fibration $PX \to X$ is given by evaluation at $1$. Its total space $PX$ is contractible. Over a field $k$ of characteristic zero, the Sullivan model of $PS^3 \to S^3$ is the commutative differential graded algebra
\[
(\bigwedge(c) \otimes k[u],\, d), \qquad |c| = 3, \quad |u| = 2, \qquad d(c) = 0, \quad d(u) = c
\]
\cite{Sul}, \cite[Section~2 and Theorem~12.1]{FH}. By the Leibniz rule, we have $d(u^r) = r c u^{r-1}$ for every $r \ge 1$. Since $\chark k = 0$, every positive integer $r$ is invertible, and the cohomology reduces to $k$ in degree $0$.

In this section, we construct a two-term differential graded (dg) algebra $Q = Q(\Gamma, \eta)$ over an arbitrary field $k$ that plays the algebraic role of this fibration.

\begin{observation}\label{obs:dg-dual-numbers}
Consider the dg dual numbers $k[\varepsilon]/(\varepsilon^2)$ with $|\varepsilon| = -1$ and zero differential. The simple dg module $k$ admits a semifree resolution with generators in degrees $-2r$ ($r \ge 0$), and $\Ext^*_{k[\varepsilon]/(\varepsilon^2)}(k, k) \cong k[u]$ with $|u| = 2$. Thus, over the untwisted tensor product $\Gamma \otimes k[\varepsilon]/(\varepsilon^2)$, an algebraic $3$-sphere $(\Gamma, X)$ satisfies $\Ext^*_{\Gamma \otimes k[\varepsilon]/(\varepsilon^2)}(X, X) \cong \bigwedge(c) \otimes k[u]$, with no transgression.
\end{observation}

The twisting of this untwisted model by $[\eta]$ can be seen informally from $A_\infty$-structures.

\begin{observation}\label{rem:a-infty-heuristic}
Suppose that a dg algebra $Q$ has cohomology $H^0(Q) = \Gamma$, $H^{-1}(Q) = \Gamma\varepsilon$, and $H^i(Q) = 0$ for $i \neq 0, -1$. For degree reasons, its minimal $A_\infty$-model has only the product $m_2$ and a single higher multiplication $m_3 \colon \Gamma^{\otimes 3} \to \Gamma\varepsilon$, whose cohomology class $[m_3]$ lies in $\HH^3(\Gamma, \Gamma)$ \cite[Theorem~1]{Kad}, \cite[Theorem~2.3, Section~2.7]{KellA}. To obtain the transgression $d(u) = c$, we want $[m_3] = [\eta]$. Below we construct $Q$ directly as a crossed extension without using $A_\infty$-algebras.
\end{observation}

To construct $Q$ explicitly, let $\Gamma$ be a finite-dimensional $k$-algebra. Equip the $\Gamma$-bimodule $\Gamma \otimes D\Gamma$ with the usual left $\Gamma$-action on $\Gamma$ and right $\Gamma$-action $(gb)(x) := g(bx)$ on $D\Gamma$, and identify $\Gamma \otimes D\Gamma$ with $\End_k(\Gamma)$ via $(a \otimes g)(x) := a\,g(x)$ for $a, x \in \Gamma$ and $g \in D\Gamma$. Under this identification, the $\Gamma$-bimodule structure on $\End_k(\Gamma)$ is given by $(a \phi b)(x) = a \phi(bx)$ for $a, b, x \in \Gamma$ and $\phi \in \End_k(\Gamma)$. Define an injective $\Gamma$-bimodule morphism $\lambda \colon \Gamma \to \Gamma \otimes D\Gamma \cong \End_k(\Gamma)$ by $\lambda(a)(x) := ax$, and put $J := \coker \lambda$. Thus we obtain a short exact sequence of $\Gamma$-bimodules
\begin{equation}\label{eq:bimod-seq}
0 \to \Gamma \xrightarrow{\ \lambda\ } \Gamma \otimes D\Gamma \xrightarrow{\ \mu\ } J \to 0.
\end{equation}
Put $z := \lambda(1) \in \Gamma \otimes D\Gamma$, the coevaluation tensor $\sum_i f_i \otimes g_i$ corresponding to $\id_\Gamma$. Then $\lambda(a) = az = za$ for all $a \in \Gamma$, and $\ker \mu = \{ az \mid a \in \Gamma \} = \{ za \mid a \in \Gamma \}$.

\begin{construction}\label{const:crossed-ext}
Let $\Gamma$ be a finite-dimensional $k$-algebra, let $\eta \colon \Gamma^{\otimes 3} \to \Gamma$ be a normalized Hochschild $3$-cocycle, and retain the exact sequence \eqref{eq:bimod-seq} and the notation $\lambda, \mu, J, z$ above.
\begin{enumerate}
\item Define a normalized $2$-cochain $\beta \colon \Gamma^{\otimes 2} \to \Gamma \otimes D\Gamma \cong \End_k(\Gamma)$ by $\beta(a, b)(x) := -\eta(a, b, x)$, and put $\alpha := \mu \circ \beta \colon \Gamma^{\otimes 2} \to J$.
\item Define a multiplication on the $k$-vector space $\Gamma' := \Gamma \oplus J$ by
\[
(a, j)(b, l) := \bigl(ab,\, al + jb + \alpha(a, b)\bigr)
\]
for $a, b \in \Gamma$ and $j, l \in J$. Then $J$ is a square-zero ideal with $\Gamma'/J \cong \Gamma$.
\item Define a two-term complex $Q = Q(\Gamma, \eta)$ concentrated in degrees $-1$ and $0$ by
\[
Q := \bigl[\, \Gamma \otimes D\Gamma \xrightarrow{\ \mu\ } \Gamma' \,\bigr],
\]
where $\Gamma \otimes D\Gamma$ lies in degree $-1$, $\Gamma'$ lies in degree $0$, and the differential is $\mu$ composed with the inclusion $J \hookrightarrow \Gamma'$. Let $\Gamma'$ act on $\Gamma \otimes D\Gamma$ on both sides through the quotient $\Gamma' \to \Gamma$ (so that $J$ acts as zero on $\Gamma \otimes D\Gamma$), and define the product of any two elements of $\Gamma \otimes D\Gamma$ to be zero.
\end{enumerate}
\end{construction}

The following lemma shows that $\Gamma'$ is a finite-dimensional algebra and that $Q$ is a dg algebra representing $[\eta]$.

\begin{lemma}\label{lem:crossed-ext}
In Construction~\ref{const:crossed-ext}, the following hold.
\begin{enumerate}
\item We have $\dH \beta = \lambda \circ \eta$, and $\alpha$ is a normalized Hochschild $2$-cocycle with values in $J$. Moreover, $\HH^i(\Gamma, \Gamma \otimes D\Gamma) = 0$ for all $i > 0$, and the connecting isomorphism $\HH^2(\Gamma, J) \xrightarrow{\sim} \HH^3(\Gamma, \Gamma)$ sends $[\alpha]$ to $[\eta]$.
\item The space $\Gamma'$ is a finite-dimensional associative unital $k$-algebra with identity $(1, 0)$, and $Q$ is a dg $k$-algebra with $H^0(Q) \cong \Gamma$, $H^{-1}(Q) = \lambda(\Gamma) \cong \Gamma$ as $\Gamma$-bimodules, and $H^i(Q) = 0$ for all $i \neq 0, -1$. The exact sequence $0 \to \Gamma \xrightarrow{\lambda} \Gamma \otimes D\Gamma \xrightarrow{\mu} \Gamma' \to \Gamma \to 0$ is a crossed extension of class $[\eta]$.
\item Up to isomorphism over $\Gamma$ restricting to the identity on $\Gamma \otimes D\Gamma$, the algebra $\Gamma'$ and the dg algebra $Q$ depend only on the cohomology class $[\eta] \in \HH^3(\Gamma, \Gamma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} For $a_1, a_2, a_3, x \in \Gamma$, using the right action by precomposition and the cocycle identity $(\dH \eta)(a_1, a_2, a_3, x) = 0$, we obtain
\begin{align*}
(\dH \beta)(a_1, a_2, a_3)(x)
&= -a_1 \eta(a_2, a_3, x) + \eta(a_1 a_2, a_3, x) - \eta(a_1, a_2 a_3, x) + \eta(a_1, a_2, a_3 x) \\
&= \eta(a_1, a_2, a_3) x.
\end{align*}
Thus $\dH \beta = \lambda \circ \eta$. Applying $\mu$ gives $\dH \alpha = 0$, and normalization of $\alpha$ follows from that of $\eta$. For any $\Gamma$-bimodule $W$, evaluation at $1 \in \Gamma$ induces an isomorphism
\[
\Hom_{\Gamma^e}(W, \End_k(\Gamma)) \xrightarrow{\ \sim\ } \Hom_{\Gamma^{\op}}(W, \Gamma),
\qquad h \longmapsto \bigl(b \mapsto h(b)(1)\bigr),
\]
with inverse $f \mapsto \bigl(b \mapsto (x \mapsto f(bx))\bigr)$. A projective resolution of $\Gamma$ as a $\Gamma$-bimodule restricts to a projective resolution of $\Gamma$ as a left $\Gamma$-module. Since $\Gamma$ is free as a left $\Gamma$-module, we obtain $\HH^i(\Gamma, \Gamma \otimes D\Gamma) \cong \Ext^i_{\Gamma^{\op}}(\Gamma, \Gamma) = 0$ for all $i > 0$. By the long exact sequence associated with $0 \to \Gamma \xrightarrow{\lambda} \Gamma \otimes D\Gamma \xrightarrow{\mu} J \to 0$, the connecting map $\HH^2(\Gamma, J) \to \HH^3(\Gamma, \Gamma)$ is an isomorphism. Since $\beta$ lifts $\alpha$ and $\dH \beta = \lambda \circ \eta$, it sends $[\alpha]$ to $[\eta]$.

\smallskip
\noindent\textup{(2)} For $x_1, x_2, x_3 \in \Gamma'$ with images $a, b, c \in \Gamma$, the terms in the associator $(x_1 x_2) x_3 - x_1 (x_2 x_3)$ involving $J$ cancel by the $\Gamma$-bimodule axioms, and the remaining $J$-component is $-(\dH \alpha)(a, b, c) = 0$. Normalization of $\alpha$ implies that $(1, 0)$ is the identity of $\Gamma'$. In $Q$, associativity follows from the $\Gamma$-bimodule structure on $\Gamma \otimes D\Gamma$ and $(\Gamma \otimes D\Gamma)^2 = 0$. The differential is $\Gamma'$-bilinear since $J^2 = 0$. For $u, u' \in \Gamma \otimes D\Gamma$, the Leibniz rule reduces to $\mu(u) u' = u \mu(u') = 0$, which holds because $J$ acts as zero on $\Gamma \otimes D\Gamma$. Thus $Q$ is a dg $k$-algebra, and clearly $H^0(Q) \cong \Gamma$, $H^{-1}(Q) = \lambda(\Gamma) \cong \Gamma$, and $H^i(Q) = 0$ for $i \neq 0, -1$. The same identity $\mu(u) u' = u \mu(u') = 0$ shows that the exact sequence is a crossed module. Taking the section $s(a) := (a, 0)$ gives defect $s(a) s(b) - s(ab) = \alpha(a, b)$, lifted to $\beta(a, b) \in \Gamma \otimes D\Gamma$, whose obstruction is
\[
s(a) \beta(b, c) - \beta(ab, c) + \beta(a, bc) - \beta(a, b) s(c) = (\lambda \circ \eta)(a, b, c).
\]
Thus the crossed extension has class $[\eta]$.

\smallskip
\noindent\textup{(3)} Suppose that $\eta' = \eta + \dH \rho$ for a normalized Hochschild $2$-cochain $\rho \colon \Gamma^{\otimes 2} \to \Gamma$. Define $\theta \colon \Gamma \to \Gamma \otimes D\Gamma \cong \End_k(\Gamma)$ by $\theta(a)(x) := -\rho(a, x)$. Then $\theta$ is normalized and
\[
(\beta' - \beta)(a, b)(x)
= -a \rho(b, x) + \rho(ab, x) - \rho(a, bx) + \rho(a, b) x
= (\dH \theta + \lambda \circ \rho)(a, b)(x).
\]
Putting $\bar{\theta} := \mu \circ \theta \colon \Gamma \to J$, we obtain $\alpha' = \alpha + \dH \bar{\theta}$. Then the map $(a, j) \mapsto (a, j - \bar{\theta}(a))$ gives an algebra isomorphism from $\Gamma'$ (for $\eta$) to the corresponding algebra for $\eta'$, since $\alpha'(a, b) - a \bar{\theta}(b) - \bar{\theta}(a) b = \alpha(a, b) - \bar{\theta}(ab)$ (with inverse $(a, j) \mapsto (a, j + \bar{\theta}(a))$). Since it fixes $J$ and induces the identity on $\Gamma$, extending it by the identity in degree $-1$ gives an isomorphism of dg algebras over $\Gamma$.
\end{proof}

We refer the reader to \cite[Theorem~3.2]{BM} and \cite[Definition~3.1.1, Lemma~3.4.1]{BP} for the general correspondence between crossed extensions and $\HH^3(\Gamma, \Gamma)$.

\begin{example}\label{ex:q-trivial}
Take $\Gamma = k$ and $\eta = 0$. Then $\lambda \colon k \to k \otimes Dk$ is an isomorphism, $J = 0$, $\Gamma' = k$, and $Q(k, 0)$ is isomorphic to the dg dual numbers $k[\varepsilon]/(\varepsilon^2)$ of Observation~\ref{obs:dg-dual-numbers}.
\end{example}

\medskip\noindent\textbf{Realization by one additional projective.}
To realize the two-term dg algebra $Q$ above by an ordinary finite-dimensional algebra, consider the effect of contracting a projective module via Drinfeld's dg quotient \cite[Section~3.1]{Dri}. Given an algebra $\Lambda$ with orthogonal idempotents $\bar{v}$ and $v$ satisfying $\bar{v} + v = 1$, formally adjoining an element $h$ of degree $-1$ with $dh = v$ implies that elements $fhg$ (for $f \in \bar{v}\Lambda v$ and $g \in v\Lambda\bar{v}$) satisfy $d(fhg) = fg$ and $(fhg)(f'hg') = fh(gf')hg'$. If every reverse product $gf' \in v\Lambda v$ is zero, then the degree-$(-1)$ part squares to zero and the multiplication $f \cdot g$ becomes a differential. Reversing this procedure leads directly to the following matrix algebra.

\begin{definition}\label{def:realization-L}
Let $\Gamma$ be a finite-dimensional $k$-algebra, let $\eta \colon \Gamma^{\otimes 3} \to \Gamma$ be a normalized Hochschild $3$-cocycle, and retain the notation $J, \mu, \Gamma'$ of Construction~\ref{const:crossed-ext}. Define the finite-dimensional $k$-algebra
\[
\Lambda = \Lambda(\Gamma, \eta) := \begin{pmatrix} \Gamma' & \Gamma \\ D\Gamma & k \end{pmatrix},
\]
with diagonal idempotents $\bar{v}$ and $v$ (so that $\bar{v} + v = 1$, $\bar{v} \Lambda \bar{v} = \Gamma'$, $\bar{v} \Lambda v = \Gamma$, $v \Lambda \bar{v} = D\Gamma$, and $v \Lambda v = k$), where the multiplication is defined as follows.
\begin{enumerate}
\item $\Gamma'$ acts on the left of $\bar{v}\Lambda v = \Gamma$ and on the right of $v\Lambda\bar{v} = D\Gamma$ through the quotient $\Gamma' \to \Gamma$.
\item $k$ acts by scalar multiplication on $\bar{v}\Lambda v = \Gamma$ and $v\Lambda\bar{v} = D\Gamma$.
\item For $f \in \bar{v}\Lambda v = \Gamma$ and $g \in v\Lambda\bar{v} = D\Gamma$, put $f \cdot g := \mu(f \otimes g) \in J \subset \Gamma'$ and $g \cdot f := 0 \in k$.
\end{enumerate}
\end{definition}

Associativity of $\Lambda$ follows immediately from the $\Gamma$-bilinearity of $\mu$, together with the facts that $J^2 = 0$, that $J$ acts as zero on $\bar{v}\Lambda v = \Gamma$ and $v\Lambda\bar{v} = D\Gamma$, and that the reverse product $(v\Lambda\bar{v})(\bar{v}\Lambda v)$ is zero. Since $\dim_k \Gamma' = \dim_k(\Gamma \otimes D\Gamma) = (\dim_k \Gamma)^2$, we have
\begin{equation}\label{eq:L-dim}
\dim_k \Lambda = (\dim_k \Gamma + 1)^2.
\end{equation}
Moreover, $\Lambda v \Lambda = \bigl(\begin{smallmatrix} J & \Gamma \\ D\Gamma & k \end{smallmatrix}\bigr)$, thus $\Lambda / \Lambda v \Lambda \cong \Gamma'/J \cong \Gamma$. For a module $X \in \modcat \Gamma$, we denote by $N \in \modcat \Lambda$ the \emph{inflation} of $X$ along the quotient map $\Lambda \to \Gamma$. In particular, $Nv = 0$ and $\dim_k N = \dim_k X$. Put $P_{\bar{v}} := \bar{v} \Lambda$ and $P_v := v \Lambda$. Then $\End_\Lambda(P_v) \cong k$, $\Hom_\Lambda(P_v, P_{\bar{v}}) \cong \Gamma$, and $\Hom_\Lambda(P_{\bar{v}}, P_v) \cong D\Gamma$.

Up to algebra isomorphism over $\Gamma$, the algebra $\Lambda(\Gamma, \eta)$ depends only on the cohomology class $[\eta] \in \HH^3(\Gamma, \Gamma)$: the isomorphism $(a, j) \mapsto (a, j - \bar{\theta}(a))$ in Lemma~\ref{lem:crossed-ext}\textup{(3)} extends by $\id_\Gamma$, $\id_{D\Gamma}$, and $\id_k$ on the other three blocks, since it induces the identity on $\Gamma'/J$, fixes $\mu(f \otimes g) \in J$, and the reverse product is zero.

\begin{example}\label{ex:two-cycle}
Take $\Gamma = k$ and $\eta = 0$. By Example~\ref{ex:q-trivial}, we have $\Gamma' = k$ and $J = 0$. Thus $\Lambda(k, 0)$ is the path algebra of the $2$-cycle $\bar{v} \rightleftarrows v$ modulo the square of the arrow ideal. The minimal projective resolution of the simple module $N$ at $\bar{v}$ alternates between $P_{\bar{v}}$ and $P_v$, and $\Ext^*_\Lambda(N, N) \cong k[u]$ with $|u| = 2$, agreeing with $\Ext^*_Q(k, k)$ in Observation~\ref{obs:dg-dual-numbers}.
\end{example}

In Appendix~\ref{app:mutation}, we show that $\Lambda$ realizes $Q$ via mutation: Proposition~\ref{prop:mutation-Q} constructs a complex $Y \in \per \Lambda$ with $\REnd_\Lambda(Y) \simeq Q$ and a triangle equivalence $P_v^\perp \xrightarrow{\sim} \Dcat(Q)$. The proofs in Section~\ref{sec:transgression} work directly over $\Lambda$ and do not use this result.

\section{Transgression and the regular module}\label{sec:transgression}

Throughout this section, let $\Gamma$ be a finite-dimensional $k$-algebra, let $\eta \colon \Gamma^{\otimes 3} \to \Gamma$ be a normalized Hochschild $3$-cocycle, and put $\Lambda := \Lambda(\Gamma, \eta)$ as in Definition~\ref{def:realization-L}. Unless stated otherwise, $k$ is an arbitrary field. For modules $X, X' \in \modcat \Gamma$, we denote by $N, N'$ their inflations to $\Lambda$. We compute the self-extensions, regular dual, and isotropy of inflated modules, and then show how a framed algebraic $3$-sphere gives a singular point.

\begin{lemma}\label{lem:period}
There are exact sequences of right $\Lambda$-modules and of left $\Lambda$-modules, respectively,
\[
0 \to \Gamma \xrightarrow{\ a \mapsto az\ } \Gamma \otimes v\Lambda \xrightarrow{\ \mult\ } \bar{v}\Lambda \to \Gamma \to 0,
\qquad
0 \to \Gamma \xrightarrow{\ a \mapsto za\ } \Lambda v \otimes D\Gamma \xrightarrow{\ \mult\ } \Lambda\bar{v} \to \Gamma \to 0,
\]
with projective middle terms (where $z \in \Gamma \otimes D\Gamma = \bar{v}\Lambda v \otimes v\Lambda\bar{v}$ is the coevaluation tensor of Construction~\ref{const:crossed-ext}, viewed inside $\Gamma \otimes v\Lambda$ and $\Lambda v \otimes D\Gamma$, and $\mult$ uses the identifications $\bar{v}\Lambda v = \Gamma$ and $v\Lambda\bar{v} = D\Gamma$). In particular, the following hold.
\begin{enumerate}
\item The right $\Lambda$-module $\Gamma$ admits a projective resolution of period $2$.
\item The complex $C := \Gamma \Lotimes_\Lambda \Gamma \in \Dcat(\Mod \Gamma^e)$ satisfies $H^{-2r}(C) \cong \Gamma$ as $\Gamma$-bimodules for all $r \ge 0$, and $H^n(C) = 0$ for all other $n \in \mathbb{Z}$.
\item For every $X \in \modcat \Gamma$ with inflation $N$, we have $N \Lotimes_\Lambda \Gamma \simeq X \Lotimes_\Gamma C$, whose cohomology is isomorphic to $X$ in each degree $-2r$ \textup{(}$r \ge 0$\textup{)} and is zero otherwise. In particular, if $X \neq 0$, then $\pd_\Lambda N = \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider the right components at $v$ and $\bar{v}$ of the first sequence (and symmetrically the left components at $v$ and $\bar{v}$ of the second). At $v$, the only nonzero map is $\id_\Gamma$ (resp.\ $\id_{D\Gamma}$). At $\bar{v}$, both sequences reduce to
\[
0 \longrightarrow \Gamma \xrightarrow{\ \lambda\ } \Gamma \otimes D\Gamma \xrightarrow{\ \mu\ } \Gamma' \longrightarrow \Gamma \longrightarrow 0,
\]
which is exact by Construction~\ref{const:crossed-ext}. Since $az = za$ and $(v\Lambda\bar{v})(\bar{v}\Lambda v) = 0$, the first map $a \mapsto az$ (resp.\ $a \mapsto za$) is $\Lambda$-linear with the inflated action on $\Gamma$. Thus both sequences are exact, and their middle terms are projective as direct sums of copies of $v\Lambda$ and $\bar{v}\Lambda$ (resp.\ $\Lambda v$ and $\Lambda\bar{v}$).

\smallskip
\noindent\textup{(1)} Splicing copies of the first exact sequence gives a projective resolution $P_\bullet$ of $\Gamma_\Lambda$ with $P_{2r} := \bar{v}\Lambda$ and $P_{2r+1} := \Gamma \otimes v\Lambda$ for all $r \ge 0$, where $d_{2r+1} = \mult \colon \Gamma \otimes v\Lambda \to \bar{v}\Lambda$ and $d_{2r} \colon \bar{v}\Lambda \to \Gamma \otimes v\Lambda$ is given by $x \mapsto \bar{x} z$ for $r \ge 1$ (with $\bar{x} \in \Gamma$ denoting the image of $x$ under $\bar{v}\Lambda \to \Gamma$).

\smallskip
\noindent\textup{(2)} Tensoring $P_\bullet$ over $\Lambda$ with ${}_\Lambda \Gamma$ gives $\Gamma$ in even homological degrees and $0$ in odd homological degrees (since $v\Gamma = 0$), with zero differentials. Thus $H^{-2r}(C) \cong \Gamma_\Gamma$ as right $\Gamma$-modules for all $r \ge 0$, and $H^n(C) = 0$ otherwise. To compute the left $\Gamma$-action on cohomology, lift left multiplication by $a \in \Gamma$ on $\Gamma$ to the chain map $P_\bullet \to P_\bullet$ given by left multiplication by $(a, 0) \in \Gamma'$ on $P_{2r}$ and by $a \otimes \id_{v\Lambda}$ on $P_{2r+1}$. This commutes with the differentials by the $\Gamma$-bilinearity of $\mu$ and the equality $(a \bar{x}) z = a (\bar{x} z)$. Tensoring with ${}_\Lambda \Gamma$ induces ordinary left multiplication by $a$ in each even degree (without requiring $a \mapsto (a, 0)$ to be multiplicative). Thus $H^{-2r}(C) \cong \Gamma$ as $\Gamma$-bimodules.

\smallskip
\noindent\textup{(3)} By derived associativity, we have $N \Lotimes_\Lambda \Gamma \simeq X \Lotimes_\Gamma (\Gamma \Lotimes_\Lambda \Gamma) = X \Lotimes_\Gamma C$. The first-quadrant hyper-Tor spectral sequence
\[
\Tor^\Gamma_p(X, H^{-q}(C)) \Longrightarrow H^{-p-q}(X \Lotimes_\Gamma C) \qquad (p, q \ge 0)
\]
converges and collapses to the column $p = 0$ because each $H^{-q}(C)$ is free as a left $\Gamma$-module by \textup{(2)}. This gives the stated cohomology groups. If $X \neq 0$, then $\Tor^\Lambda_{2r}(N, \Gamma) \cong X \neq 0$ for all $r \ge 0$, hence $\pd_\Lambda N = \infty$.
\end{proof}

To identify the extensions between adjacent cohomology groups of $C = \Gamma \Lotimes_\Lambda \Gamma$, put $S := k\bar{v} \times kv$ and consider the bar complex of $\Lambda$ relative to $S$, with chain modules $C_n := \Gamma \otimes_S \Lambda^{\otimes_S n} \otimes_S \Gamma$ computing $C$ in cohomological degree $-n$. Putting $w := -z = -\sum_i f_i \otimes g_i \in \Gamma \otimes D\Gamma = \bar{v}\Lambda v \otimes v\Lambda\bar{v}$, the element $[w] := -\sum_i [f_i \mid g_i]$ is a $2$-cycle, and, as we verify in the proof of Theorem~\ref{thm:insertion}, its $r$-fold concatenations $[w^r] := [w \mid \cdots \mid w]$ give $2r$-cycles generating $H^{-2r}(C) \cong \Gamma$ as a $\Gamma$-bimodule.

\begin{theorem}\label{thm:insertion}
Identify $H^{-2r}(C) \cong \Gamma$ for each $r \ge 0$ via the class of $[w^r]$ above. For every $r \ge 1$, consider the canonical truncation triangle in $\Dcat(\Mod \Gamma^e)$
\[
\Gamma[2r] \to \tau_{\ge -2r} \tau_{\le -2r+2} C \to \Gamma[2r-2] \to \Gamma[2r+1].
\]
Shifted by $[2 - 2r]$, its connecting morphism $\Gamma \to \Gamma[3]$ is $r[\eta] \in \HH^3(\Gamma, \Gamma)$.
\end{theorem}

\begin{proof}
We use the bar boundary $\partial$ with first face positive, so that $\partial[l \mid h] = \bar{l}[h] - [lh] + [l]\bar{h}$, where bars denote projection to $\Gamma$. Outer coefficients of an unadorned word are $1$, and a tensor in $\Gamma \otimes D\Gamma$ inside brackets stands for a two-letter word extended linearly. Since $S$ is semisimple, the relative bar resolution $\Gamma \otimes_S \Lambda^{\otimes_S \bullet} \otimes_S \Lambda$ is projective as a complex of right $\Lambda$-modules, and it is exact by the usual unit-insertion contraction.

\smallskip
\noindent\emph{Coordinates.}
All faces of $[w^r]$ are zero since $\mu(w) = 0$, $(v\Lambda\bar{v})(\bar{v}\Lambda v) = 0$, and both $\bar{v}\Lambda v = \Gamma$ and $v\Lambda\bar{v} = D\Gamma$ map to $0$ in $\Lambda / \Lambda v\Lambda \cong \Gamma$. To verify that $[w^r]$ generates $H^{-2r}(C)$, compare the periodic resolution $P_\bullet$ of Lemma~\ref{lem:period} with $\Gamma \otimes_S \Lambda^{\otimes_S \bullet} \otimes_S \Lambda$ before applying $- \otimes_\Lambda \Gamma$. Define a right $\Lambda$-linear chain map on generators by
\[
\bar{v} \in P_{2r} \longmapsto [w^r] \bar{v},
\qquad
f \otimes v \in P_{2r+1} \longmapsto -[w^r \mid f] v.
\]
In positive degrees, only the last face survives. In degree $2r + 1$, it gives $[w^r] f$ after the minus sign. In degree $2r > 0$, it gives $-\sum_i [w^{r-1} \mid f_i] g_i$, which matches the image of $z = \sum_i f_i \otimes g_i$. Since this chain map lifts $\id_\Gamma$, it is a homotopy equivalence of right $\Lambda$-resolutions. Tensoring over $\Lambda$ with $\Gamma$, we see that the class of $[w^r]$ freely generates $H^{-2r}(C)$ as a right $\Gamma$-module. Moreover, putting $s(a) := (a, 0) \in \Gamma'$ for $a \in \Gamma$, we have $s(a) w = w s(a)$ in $\Lambda \otimes_S \Lambda$, thus the internal faces telescope to give
\[
\partial \sum_{i=0}^{r} [w^i \mid s(a) \mid w^{r-i}] = a [w^r] - [w^r] a.
\]
Hence the classes of $[w^r]$ give the desired $\Gamma$-bimodule identifications $H^{-2r}(C) \cong \Gamma$.

\smallskip
\noindent\emph{The first connecting map.}
Put $E := \tau_{\ge -2} C$, represented in homological degrees $2, 1, 0$ by the complex $C_2 / \partial C_3 \xrightarrow{\partial} C_1 \xrightarrow{\partial} C_0$. Let $(\mathrm{Bar}_\bullet, \partial_{\mathrm{Bar}})$ be the standard bimodule bar resolution of $\Gamma$. Lift the augmentation of $\mathrm{Bar}_\bullet$ to $E$ in degrees $0, 1, 2$ by the $\Gamma$-bimodule maps
\[
b_0([\,]) := [\,],
\qquad
b_1([a]) := [s(a)],
\qquad
b_2([a \mid b]) := [s(a) \mid s(b)] - [\beta(a, b)].
\]
Since $s(a) s(b) - s(ab) = \alpha(a, b)$ and $\partial[\beta(a, b)] = -[\alpha(a, b)]$, these maps commute with the differentials in degrees $1$ and $2$. Since $\partial b_2 \partial_{\mathrm{Bar}} = b_1 \partial_{\mathrm{Bar}}^2 = 0$, the composition $b_2 \partial_{\mathrm{Bar}}$ lands in $H^{-2}(C) = \ker(C_2/\partial C_3 \to C_1)$, giving a commutative diagram
\[
\begin{tikzcd}[column sep=large]
\mathrm{Bar}_3 \arrow[r, "\partial_{\mathrm{Bar}}"] \arrow[d, "b_2 \partial_{\mathrm{Bar}}"']
  & \mathrm{Bar}_2 \arrow[r, "\partial_{\mathrm{Bar}}"] \arrow[d, "b_2"]
  & \mathrm{Bar}_1 \arrow[r, "\partial_{\mathrm{Bar}}"] \arrow[d, "b_1"]
  & \mathrm{Bar}_0 \arrow[d, "b_0"] \\
H^{-2}(C) \arrow[r, hook]
  & C_2 / \partial C_3 \arrow[r, "\partial"']
  & C_1 \arrow[r, "\partial"']
  & C_0
\end{tikzcd}
\]
For the inclusion $\iota \colon H^{-2}(C)[2] \hookrightarrow E$, use the cone differential $(x, y) \mapsto (\partial x + \iota y, -\partial y)$. Then $(b_0, b_1, b_2)$ together with second component $b_2 \partial_{\mathrm{Bar}}$ in degree $3$ lifts the augmentation of $\mathrm{Bar}_\bullet$ to $\cone(\iota) \simeq \Gamma$, hence the connecting morphism $\Gamma \to \Gamma[3]$ is represented by $b_2 \partial_{\mathrm{Bar}} \colon \mathrm{Bar}_3 \to H^{-2}(C)$.

For $x_1, x_2, x_3 \in \Gamma$, abbreviate $s_i := s(x_i)$, $\alpha_{ij} := \alpha(x_i, x_j)$, and $\beta_{ij} := \beta(x_i, x_j)$. Subtracting $\partial[s_1 \mid s_2 \mid s_3]$, we obtain modulo $\partial C_3$
\[
b_2 \partial_{\mathrm{Bar}} [x_1 \mid x_2 \mid x_3]
\equiv [\alpha_{12} \mid s_3] - [s_1 \mid \alpha_{23}]
  - x_1 [\beta_{23}] + [\beta(x_1 x_2, x_3)] - [\beta(x_1, x_2 x_3)] + [\beta_{12}] x_3.
\]
From the boundaries $\partial[\beta_{12} \mid s_3]$ and $\partial[s_1 \mid \beta_{23}]$, we obtain modulo $\partial C_3$
\[
[\alpha_{12} \mid s_3] \equiv [\beta_{12} x_3] - [\beta_{12}] x_3,
\qquad
[s_1 \mid \alpha_{23}] \equiv [x_1 \beta_{23}] - x_1 [\beta_{23}].
\]
Substituting these into the previous congruence cancels the outer-coefficient terms and gives, by Lemma~\ref{lem:crossed-ext}\textup{(1)},
\[
b_2 \partial_{\mathrm{Bar}} [x_1 \mid x_2 \mid x_3]
\equiv -[(\dH \beta)(x_1, x_2, x_3)]
= -[\lambda(\eta(x_1, x_2, x_3))].
\]
For every $d \in \Gamma$, we have $\partial[s(d) \mid w] = d [w] - [dw]$, thus $[dw]$ represents $d$ in our coordinates. Since $\lambda(d) = dz = -dw$, the cycle $-[\lambda(\eta(x_1, x_2, x_3))] = [\eta(x_1, x_2, x_3) w]$ represents $\eta(x_1, x_2, x_3)$. This proves the claim for $r = 1$.

\smallskip
\noindent\emph{Insertion.}
For each $j \ge 0$, define a $\Gamma$-bimodule map $\ins_j \colon C[2j] \to C$ on words by
\[
[l_1 \mid \cdots \mid l_n] \longmapsto
\sum_{\substack{a_0 + \cdots + a_n = j \\ a_i \ge 0}}
[w^{a_0} \mid l_1 \mid w^{a_1} \mid \cdots \mid l_n \mid w^{a_n}],
\]
with empty blocks omitted (for $n = 0$, the value is $[w^j]$). In $\Lambda \otimes_S \Lambda$, we have $l w = w l$ for every $l \in \Lambda$ (for $l \in \Gamma'$ this follows from $az = za$, and the remaining blocks give $0$ on both sides by idempotents and $(v\Lambda\bar{v})(\bar{v}\Lambda v) = 0$). In particular, $\ins_j$ respects balancing over $S$ and is well-defined.

We check that $\ins_j$ is a chain map. Faces inside an inserted block $w$, between consecutive copies of $w$, or at an outer end occupied by $w$ are zero as above. The face multiplying $l_i$ by the first letter of an adjacent $w$ on its right pairs with the face multiplying the last letter of an adjacent $w$ on its left by $l_i$ in the summand where that copy of $w$ moves across $l_i$. These two products agree by $l_i w = w l_i$ and have face indices differing by $1$, thus they cancel. The remaining faces occur at empty gaps and correspond bijectively to applying $\ins_j$ after taking the original face, with the same sign since each $w$ has even length $2$. Thus $\ins_j$ is a chain map.

In $[w^m]$, only the $m + 1$ gaps between complete copies of $w$ and at the two ends lie at vertex $\bar{v}$ (the internal balancing inside each $w$ is over $kv$, and $vw = wv = 0$). Thus $\ins_j([w^m]) = \binom{m + j}{j} [w^{m + j}]$. For each $r \ge 1$, denote by $\kappa_r \colon \Gamma \to \Gamma[3]$ the shifted connecting morphism in the statement. By naturality of truncation for $\ins_{r-1}$ followed by the even shift $[2 - 2r]$, we obtain a commutative square
\[
\begin{tikzcd}[column sep=large]
\Gamma \arrow[r, "\kappa_1"] \arrow[d, "\id_\Gamma"'] & \Gamma[3] \arrow[d, "r"] \\
\Gamma \arrow[r, "\kappa_r"'] & \Gamma[3]
\end{tikzcd}
\]
since $\binom{0 + r - 1}{r - 1} = 1$ and $\binom{1 + r - 1}{r - 1} = r$. Therefore, $\kappa_r = r \kappa_1 = r [\eta]$.
\end{proof}

\begin{corollary}\label{cor:transgression}
Let $X, X' \in \modcat \Gamma$ satisfy $\Ext^i_\Gamma(X, X') = 0$ for all $i \notin \{0, 3\}$, and let $N, N'$ be their inflations to $\Lambda$. Then $\Ext^1_\Lambda(N, N') = 0$, and for every $r \ge 1$ there is an exact sequence of $k$-vector spaces
\[
0 \to \Ext^{2r}_\Lambda(N, N') \to \Hom_\Gamma(X, X') \xrightarrow{\ \phi \mapsto r (\phi \circ \eta_X)\ } \Ext^3_\Gamma(X, X') \to \Ext^{2r+1}_\Lambda(N, N') \to 0.
\]
In particular, if $(\Gamma, X)$ satisfies \ref{cond:S1} and \ref{cond:S4}, then for $X' = X$ the middle map is $k \to kc$, $1 \mapsto rc$. Thus $\REnd_\Lambda(N) \simeq k$ if $\chark k = 0$, and $\Ext^{2p}_\Lambda(N, N) \neq 0$ if $\chark k = p > 0$.
\end{corollary}

\begin{proof}
Put $C_X := N \Lotimes_\Lambda \Gamma \simeq X \Lotimes_\Gamma C$. By derived extension of scalars and Lemma~\ref{lem:period}\textup{(3)}, we have $\RHom_\Lambda(N, N') \simeq \RHom_\Gamma(C_X, X')$, and $H^{-2s}(C_X) \cong X$ for all $s \ge 0$ with all other cohomology zero. The hyper-Tor argument of Lemma~\ref{lem:period}\textup{(3)} applies naturally to every truncation of $C$. Applying $X \Lotimes_\Gamma -$ to the truncation triangle of Theorem~\ref{thm:insertion} gives, for each $r \ge 1$, a distinguished triangle
\[
X[2r] \longrightarrow K \longrightarrow X[2r - 2] \xrightarrow{\ r \eta_X[2r - 2]\ } X[2r + 1],
\]
where $K := \tau_{\le -2r + 2} \tau_{\ge -2r} C_X$.

Since $\tau_{\le -2} C_X$ is concentrated in degrees $\le -2$, the truncation $C_X \to X$ induces $\Ext^1_\Lambda(N, N') \cong \Ext^1_\Gamma(X, X') = 0$. Now fix $r \ge 1$ and let $n \in \{2r, 2r + 1\}$. Since $\tau_{\le -2r - 2} C_X$ is concentrated in degrees $\le -2r - 2$, it has no nonzero morphisms in $\Dcat(\Mod \Gamma)$ to $X'[n]$ or $X'[n - 1]$, thus replacing $C_X$ by $\tau_{\ge -2r} C_X$ does not change $\Hom_{\Dcat(\Mod \Gamma)}(-, X'[n])$. On the other hand, the quotient $\tau_{\ge -2r + 4} C_X$ of $\tau_{\ge -2r} C_X$ by $K$ has a finite filtration with successive quotients $X[2s]$ for $0 \le s \le r - 2$. For these $s$, we have $n - 2s \ge 4$, hence $\Hom_{\Dcat(\Mod \Gamma)}(X[2s], X'[n]) = \Hom_{\Dcat(\Mod \Gamma)}(X[2s], X'[n + 1]) = 0$. Thus restriction along $K \to \tau_{\ge -2r} C_X$ gives isomorphisms $\Ext^n_\Lambda(N, N') \cong \Hom_{\Dcat(\Mod \Gamma)}(K, X'[n])$ for $n = 2r, 2r + 1$.

Applying $\Hom_{\Dcat(\Mod \Gamma)}(-, X')$ to the distinguished triangle for $K$ above gives the exact sequence, since the flanking terms are $\Ext^2_\Gamma(X, X') = 0$ and $\Ext^1_\Gamma(X, X') = 0$, and the connecting map sends $\phi[2r + 1]$ to $\phi[2r + 1] \circ r \eta_X[2r - 2]$, which identifies after shifting with $r (\phi \circ \eta_X)$.

Finally, assume that $(\Gamma, X)$ satisfies \ref{cond:S1} and \ref{cond:S4}, and take $X' = X$. Then the middle map sends $\id_X$ to $rc$. Since inflation preserves $\End_\Gamma(X) \cong k$, if $\chark k = 0$ then every middle map is an isomorphism and $\REnd_\Lambda(N) \simeq k$. If $\chark k = p > 0$, then the middle map for $r = p$ is zero, hence $\Ext^{2p}_\Lambda(N, N) \cong k \neq 0$.
\end{proof}

\begin{remark}\label{rem:char-p-divided}
The exact sequence of Corollary~\ref{cor:transgression} is the algebraic counterpart of the differential $d(u^r) = r c u^{r-1}$ in the rational Sullivan model of $PS^3 \to S^3$ from Section~\ref{sec:dg}. Topologically, $PS^3$ is contractible over every field $k$: the Pontryagin algebra $H_*(\Omega S^3; k) \cong k[t]$ has a primitive generator of degree $2$ \cite[Theorem~4J.1]{Hat}, so its graded dual $H^*(\Omega S^3; k)$ is the divided power algebra on generators $u^{[r]}$ ($r \ge 0$) with $|u^{[r]}| = 2r$ and $u^{[r]} u^{[s]} = \binom{r+s}{r} u^{[r+s]}$. In the Serre spectral sequence of $\Omega S^3 \to PS^3 \to S^3$, putting $c = d_3(u^{[1]})$, the differentials $d_3(u^{[r]}) = c u^{[r-1]}$ ($r \ge 1$) follow from the integral relation $(u^{[1]})^r = r!\,u^{[r]}$ and change of coefficients, giving $E_4 = k$ in every characteristic. In our algebraic setting, under \ref{cond:S1} and \ref{cond:S4}, the binomial coefficients appear instead on the $\Tor$ side via $\ins_j([w^m]) = \binom{m+j}{j} [w^{m+j}]$ in Theorem~\ref{thm:insertion}, while the maps on $\Ext$ behave like $d(u^r) = r c u^{r-1}$ on $\bigwedge(c) \otimes k[u]$. Since $\Ext^{2p}_\Lambda(N, N) \cong k$ when $\chark k = p > 0$, it is natural to ask whether one can realize a divided-power transgression in positive characteristic.
\end{remark}

\begin{example}\label{ex:degenerate-transgression}
Take $\Gamma = k$, $\eta = 0$, and $X = k$. Since $\eta_X = 0$, we obtain $\Ext^{2r}_\Lambda(N, N) \cong k$ for all $r \ge 0$ and $\Ext^{2r+1}_\Lambda(N, N) = 0$ by Corollary~\ref{cor:transgression}, matching $\Ext^*_\Lambda(N, N) \cong k[u]$ in Example~\ref{ex:two-cycle}.
\end{example}

Next, we compute the regular dual and show that inflation preserves isotropy.

\begin{proposition}\label{prop:reg-dual}
For $X \in \modcat \Gamma$ with inflation $N$, view $X^* = \RHom_\Gamma(X, \Gamma)$ as a complex of left $\Lambda$-modules by inflation. Then there is a distinguished triangle in $\Dcat(\Mod \Lambda^{\op})$
\[
X^* \to \Lambda v \otimes DX \to \RHom_\Lambda(N, \Lambda) \to X^*[1].
\]
In particular, $\Ext^n_\Lambda(N, \Lambda) \cong \Ext^{n+1}_\Gamma(X, \Gamma)$ as left $\Lambda$-modules for all $n \ge 1$, and $N \in \Dbd(\Lambda)$ if and only if $X \in \Dbd(\Gamma)$.
\end{proposition}

\begin{proof}
Consider the two-term $\Lambda$-bimodule complex $\mathcal{P} := [\Lambda v \otimes v\Lambda \xrightarrow{\mult} \Lambda]$ in degrees $-1$ and $0$. Its $v$-row is $v\Lambda \xrightarrow{\id} v\Lambda$, which is contractible, and its $\bar{v}$-row is $\Gamma \otimes v\Lambda \xrightarrow{\mult} \bar{v}\Lambda$ from Lemma~\ref{lem:period}. Since $(v\Lambda\bar{v})(\bar{v}\Lambda v) = 0$, the kernel is $\lambda(\Gamma) \cong \Gamma$ with both actions factoring through $\Lambda \to \Gamma$, and the cokernel is $\Gamma$. Thus we have a truncation triangle in $\Dcat(\Mod \Lambda^e)$
\[
\Gamma[1] \longrightarrow \mathcal{P} \longrightarrow \Gamma \xrightarrow{\ \epsilon\ } \Gamma[2].
\]
Forgetting the left action, the contractible $v$-row drops out, and $\epsilon$ is represented by the $2$-extension of Lemma~\ref{lem:period}. In the periodic resolution $P_\bullet$ of Lemma~\ref{lem:period}\textup{(1)}, $\epsilon$ is represented by the projection $\pi \colon P_2 = \bar{v}\Lambda \to \Gamma$ (indeed, $\id_\Gamma$ lifts in degrees $0$ and $1$, and $d_2(x) = \bar{x} z$).

Applying $\Hom_\Lambda(-, \Gamma)$ to $P_\bullet$ gives $\Gamma$ in even degrees and $0$ in odd degrees. We claim that postcomposition with $\epsilon$ induces isomorphisms
\[
\Ext^n_\Lambda(\Gamma, \Gamma) \xrightarrow{\ \sim\ } \Ext^{n+2}_\Lambda(\Gamma, \Gamma) \qquad (n \ge 0).
\]
For odd $n$, both sides are zero. For $n = 2r$, represent a class by the map $P_{2r} \to \Gamma$, $x \mapsto a \bar{x}$, for $a \in \Gamma$. Since $P_{\bullet + 2r} = P_\bullet$ is periodic, the multiplication lifts of Lemma~\ref{lem:period}\textup{(2)} give a commutative diagram
\[
\begin{tikzcd}[column sep=large]
\cdots \arrow[r] & P_{2r+2} \arrow[r, "d_2"] \arrow[d, "{(a,0)\cdot}"']
  & P_{2r+1} \arrow[r, "d_1"] \arrow[d, "a \otimes \id"']
  & P_{2r} \arrow[r, "\pi"] \arrow[d, "{(a,0)\cdot}"]
  & \Gamma \arrow[r] \arrow[d, "a\cdot"] & 0 \\
\cdots \arrow[r] & \bar{v}\Lambda \arrow[r, "d_2"']
  & \Gamma \otimes v\Lambda \arrow[r, "d_1"']
  & \bar{v}\Lambda \arrow[r, "\pi"']
  & \Gamma \arrow[r] & 0
\end{tikzcd}
\]
Composing with $\pi$ in degree $2r + 2$ gives $x \mapsto a \bar{x}$ again, proving the claim.

Applying $\RHom_\Lambda(\Gamma, -)$ to the truncation triangle for $\mathcal{P}$, we deduce that $\RHom_\Lambda(\Gamma, \mathcal{P})$ has cohomology concentrated in degree $-1$, where $\Gamma[1] \to \mathcal{P}$ induces an isomorphism $\Hom_\Lambda(\Gamma, \Gamma) \cong \Gamma$. This respects the left $\Lambda$-action on the target and the right $\Gamma$-action by precomposition, thus $\RHom_\Lambda(\Gamma, \mathcal{P}) \simeq \Gamma[1]$ as a complex of $(\Lambda, \Gamma)$-bimodules. By derived adjunction along $\Lambda \to \Gamma$, we obtain
\[
\RHom_\Lambda(N, \mathcal{P}) \simeq \RHom_\Gamma(X, \RHom_\Lambda(\Gamma, \mathcal{P})) \simeq X^*[1].
\]

Next, applying $\Hom_\Lambda(-, v\Lambda)$ to $P_\bullet$ gives the complex starting in degree $0$
\[
D\Gamma \xrightarrow{\ 0\ } D\Gamma \xrightarrow{\ \id_{D\Gamma}\ } D\Gamma \xrightarrow{\ 0\ } D\Gamma \xrightarrow{\ \id_{D\Gamma}\ } D\Gamma \longrightarrow \cdots.
\]
Here the zero maps follow from $(v\Lambda\bar{v})(\bar{v}\Lambda v) = 0$, and the alternating maps send $h \in D\Gamma$ to $\sum_i h(f_i) g_i = h$ because $z = \sum_i f_i \otimes g_i$ is the coevaluation tensor (so $x = \sum_i f_i g_i(x)$ for all $x \in \Gamma$). Thus $\RHom_\Lambda(\Gamma, v\Lambda)$ is concentrated in degree $0$, where it is $\Hom_\Lambda(\Gamma, v\Lambda) \cong D\Gamma$ as a right $\Gamma$-module. Since $D\Gamma$ is injective and $\Lambda v$ is finite-dimensional, adjunction gives
\[
\RHom_\Lambda(N, \Lambda v \otimes v\Lambda) \simeq \Lambda v \otimes \RHom_\Gamma(X, D\Gamma) \simeq \Lambda v \otimes DX
\]
in $\Dcat(\Mod \Lambda^{\op})$, concentrated in degree $0$. Applying $\RHom_\Lambda(N, -)$ to the distinguished triangle $\Lambda v \otimes v\Lambda \xrightarrow{\mult} \Lambda \to \mathcal{P} \to (\Lambda v \otimes v\Lambda)[1]$ and rotating gives the desired triangle. Taking cohomology immediately gives the remaining assertions.
\end{proof}

Using Proposition~\ref{prop:reg-dual}, we show that inflation preserves isotropy.

\begin{proposition}\label{prop:isotropy-L}
Let $X \in \modcat \Gamma$ with inflation $N$. If $X \in \Dbd(\Gamma)$ is isotropic, then $N$ is isotropic.
\end{proposition}

\begin{proof}
Since $\Lambda v$ is projective as a left $\Lambda$-module and $Nv = 0$, we have $N \Lotimes_\Lambda \Lambda v = 0$. Applying $N \Lotimes_\Lambda -$ to the distinguished triangle of Proposition~\ref{prop:reg-dual} gives
\[
N \Lotimes_\Lambda N^* \simeq (N \Lotimes_\Lambda X^*)[1] \simeq \bigl((N \Lotimes_\Lambda \Gamma) \Lotimes_\Gamma X^*\bigr)[1],
\]
where the second isomorphism factors inflation of $X^*$ through ${}_\Lambda \Gamma_\Gamma$ and applies derived associativity.

Since $X \in \Dbd(\Gamma)$, choose $b \in \mathbb{Z}$ with $H^{>b}(X^*) = 0$, and put $C_N := N \Lotimes_\Lambda \Gamma$. By Lemma~\ref{lem:period}\textup{(3)}, for each $s \ge 0$, the truncation $\tau_{\ge -2s} C_N$ has a finite filtration with successive quotients $X[2r]$ for $0 \le r \le s$. Since $X$ is isotropic, we have $X \Lotimes_\Gamma X^* \simeq 0$, thus $(\tau_{\ge -2s} C_N) \Lotimes_\Gamma X^* \simeq 0$ for every $s \ge 0$. On the other hand, $\tau_{\le -2s - 2} C_N$ and $X^*$ admit projective resolutions bounded above by $-2s - 2$ and $b$, respectively, so $(\tau_{\le -2s - 2} C_N) \Lotimes_\Gamma X^*$ is concentrated in degrees at most $b - 2s - 2$. For any fixed $n \in \mathbb{Z}$, choosing $s \gg 0$ shows that $H^n(C_N \Lotimes_\Gamma X^*) \cong H^n((\tau_{\ge -2s} C_N) \Lotimes_\Gamma X^*) = 0$. Hence $N \Lotimes_\Lambda N^* \simeq 0$.
\end{proof}

Now we are ready to prove the main theorem of this section, passing from a framed algebraic $3$-sphere to a singular point.

\begin{theorem}\label{thm:three-sphere}
Assume that $\chark k = 0$. Let $(\Gamma, X)$ be an algebraic $3$-sphere framed by $\eta \in \HH^3(\Gamma, \Gamma)$. Take a normalized Hochschild $3$-cocycle representing $\eta$, put $\Lambda := \Lambda(\Gamma, \eta)$, and let $N$ be the inflation of $X$ to $\Lambda$. Then the following hold.
\begin{enumerate}
\item We have $\dim_k \Lambda = (\dim_k \Gamma + 1)^2$, $\dim_k N = \dim_k X$, $\REnd_\Lambda(N) \simeq k$, and $\pd_\Lambda N = \infty$.
\item We have $\Ext^n_\Lambda(N, \Lambda) \cong \Ext^{n+1}_\Gamma(X, \Gamma)$ for all $n \ge 1$, the module $N$ lies in $\Dbd(\Lambda)$, and $N$ is isotropic.
\item The module $N$ is a singular point of $\Dbd(\Lambda)/\per \Lambda$, and $\thick(N) \simeq \Db(\modcat k)$ embeds fully faithfully into $\Dsg(\Lambda)$. Moreover, for every integer $j \ge 0$ such that $\Ext^i_\Gamma(X, \Gamma) = 0$ for all $i > j + 1$, the module $M := \Omega^j_\Lambda N$ satisfies $\pd_\Lambda M = \infty$, $\Ext^i_\Lambda(M, M \oplus \Lambda) = 0$ for all $i > 0$, and $\uEnd_\Lambda(M) \cong k$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)} The dimension formulas follow from \eqref{eq:L-dim} and the fact that inflation along the surjection $\Lambda \to \Gamma'/J \cong \Gamma$ preserves the underlying $k$-vector space. Since $\chark k = 0$, conditions \ref{cond:S1} and \ref{cond:S4} allow us to apply Corollary~\ref{cor:transgression}, giving $\REnd_\Lambda(N) \simeq k$. Since $X \neq 0$ by \ref{cond:S1}, we have $\pd_\Lambda N = \infty$ by Lemma~\ref{lem:period}\textup{(3)}.

\smallskip
\noindent\textup{(2)} The isomorphism $\Ext^n_\Lambda(N, \Lambda) \cong \Ext^{n+1}_\Gamma(X, \Gamma)$ for $n \ge 1$ and the membership $N \in \Dbd(\Lambda)$ follow from Proposition~\ref{prop:reg-dual} and \ref{cond:S2}. By Proposition~\ref{prop:isotropy-L} and \ref{cond:S3}, the module $N$ is isotropic.

\smallskip
\noindent\textup{(3)} By \textup{(1)} and \textup{(2)}, we can apply Corollary~\ref{cor:target} to $N$, which shows that $N$ is a singular point of $\Dbd(\Lambda)/\per \Lambda$ and that $\thick(N) \simeq \Db(\modcat k)$ embeds fully faithfully into $\Dsg(\Lambda)$. For the final assertion, if $j \ge 0$ satisfies $\Ext^m_\Gamma(X, \Gamma) = 0$ for all $m > j + 1$, then $\Ext^i_\Lambda(N, \Lambda) \cong \Ext^{i+1}_\Gamma(X, \Gamma) = 0$ for all $i > j$ by \textup{(2)}, thus Corollary~\ref{cor:target}\textup{(b)} applies.
\end{proof}

\section{The family of counterexamples}\label{sec:family}

In this section, we combine the results of Sections~\ref{sec:circle}--\ref{sec:transgression} to prove Theorem~\ref{introthm:family}.

\begin{theorem}\label{thm:family}
Assume that $\chark k = 0$. For $i = 1, 2$, let $A_i$ be a finite-dimensional nonnegatively graded self-injective $k$-algebra with $(A_i)_0 = k$ and $A_i \neq k$, and let $q_i \in k^\times$ be an element of infinite multiplicative order (for instance, $q_1 = q_2 = 2$). The choices for $i = 1, 2$ are independent and may coincide. Put
\[
B_i := \mathrm{T}(A_i, q_i), \qquad V_i := V(1) \in \modcat B_i, \qquad \Gamma := B_1 \star B_2, \qquad X := V_1 \star V_2,
\]
let $\eta$ be the normalized Hochschild $3$-cocycle on $\Gamma$ from Proposition~\ref{prop:hh-lift}, put $\Lambda := \Lambda(\Gamma, \eta)$, and let $N$ be the inflation of $X$ to $\Lambda$. Then $\dim_k N = 8$, and we have
\begin{align*}
\REnd_\Lambda(N) &\simeq k, &
N \Lotimes_\Lambda \RHom_\Lambda(N, \Lambda) &\simeq 0, \\
\Ext^2_\Lambda(N, \Lambda) &\cong k^8, &
\Ext^i_\Lambda(N, \Lambda) &= 0 \quad (i \neq 0, 2).
\end{align*}
In particular, $N$ is exceptional both in $\Db(\Lambda)$ and in $\Dsg(\Lambda)$. Moreover, for every integer $j \ge 2$, the module $M := \Omega^j_\Lambda N$ satisfies
\[
\pd_\Lambda M = \infty,
\qquad
\Ext^i_\Lambda(M, M \oplus \Lambda) = 0 \quad (i > 0),
\qquad
\uEnd_\Lambda(M) \cong k.
\]
The threshold $j \ge 2$ is sharp, since $\Ext^1_\Lambda(\Omega_\Lambda N, \Lambda) \cong \Ext^2_\Lambda(N, \Lambda) \neq 0$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:alg-circle}, $(B_1, V_1)$ and $(B_2, V_2)$ are framed algebraic circles with $\dim_k V_i = 2$, and each $\Ext^*_{B_i}(V_i, B_i)$ is concentrated in degree $1$ of dimension $2$. By \eqref{eq:join-dims}, we have $\dim_k X = 2 + 2 + 2 \cdot 2 = 8$. By Theorem~\ref{thm:join}, $(\Gamma, X)$ is an algebraic $3$-sphere framed by $[\eta]$, and $\Ext^*_\Gamma(X, \Gamma)$ is concentrated in degree $3$ of dimension $2 \cdot 2 + 2 + 2 = 8$. In particular, $\Ext^i_\Gamma(X, \Gamma) = 0$ for all $i > 3$, thus Theorem~\ref{thm:three-sphere} gives all the assertions about $N$ and about $M = \Omega^j_\Lambda N$ for every $j \ge 2$. Finally, dimension shifting gives $\Ext^1_\Lambda(\Omega_\Lambda N, \Lambda) \cong \Ext^2_\Lambda(N, \Lambda) \neq 0$, and $N$ itself also has $\Ext^2_\Lambda(N, \Lambda) \neq 0$, thus the bound $j \ge 2$ is sharp.
\end{proof}

Table~\ref{tab:stages} summarizes the self-extensions and positive regular extensions at each step of Theorem~\ref{thm:family}.

\begin{table}[ht]
\centering
\caption{Invariants across the three stages of Theorem~\ref{thm:family}.}\label{tab:stages}
\begin{tabular}{lll}
\toprule
Module & Degrees of ordinary $=$ singular self-maps & Positive regular $\Ext$ \\
\midrule
$V_i$ over $B_i$ & $0, 1$ & $k^2$ in degree $1$ \\
$X$ over $\Gamma$ & $0, 3$ & $k^8$ in degree $3$ \\
$N$ over $\Lambda$ & $0$ & $k^8$ in degree $2$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}\label{rem:smallest-numerics}
For the smallest inputs $A_1 = A_2 = k[x]/(x^2)$ in Theorem~\ref{thm:family}, we have $\dim_k B_i = 8$. By \eqref{eq:join-dims} and \eqref{eq:L-dim}, we obtain $\dim_k \Gamma = 8 + 8 + 64 + 16 + 16 = 112$ and $\dim_k \Lambda = 113^2 = 12{,}769$.
\end{remark}

\appendix

\section{Mutation and the differential graded algebra \texorpdfstring{$Q$}{Q}}\label{app:mutation}

In this appendix, we retain the notation $\Gamma$, $\eta$, $\Gamma'$, $J$, $\mu$, $Q = Q(\Gamma, \eta)$, $\Lambda = \Lambda(\Gamma, \eta)$, $\bar{v}$, $v$, $P_v = v\Lambda$, and $P_{\bar{v}} = \bar{v}\Lambda$ from Section~\ref{sec:dg}, and verify that $\Lambda$ realizes the two-term dg algebra $Q$ via mutation. We denote by $\Dcat(Q)$ the unbounded derived category of right dg $Q$-modules.

\begin{proposition}\label{prop:mutation-Q}
Put $Y := \cone(\Gamma \otimes P_v \xrightarrow{\ev} P_{\bar{v}}) \in \per \Lambda$, where $\ev(f \otimes x) := fx$ (viewing $f \in \Gamma$ inside $\bar{v}\Lambda v$). Then the following hold.
\begin{enumerate}
\item $\RHom_\Lambda(P_v, Y) \simeq 0$.
\item The dg endomorphism algebra $\End^\bullet_\Lambda(Y)$ is concentrated in degrees $-1, 0, 1$, where it takes the form
\[
\Gamma \otimes D\Gamma \xrightarrow{\ (\mu, 0)\ } \Gamma' \oplus \End_k(\Gamma) \xrightarrow{\ (t', \phi) \mapsto \phi - \mathrm{L}_{t'}\ } \End_k(\Gamma),
\]
with $\mathrm{L}_{t'}$ denoting left multiplication by $t'$ on $\Gamma$ through $\Gamma' \to \Gamma$. The second map is surjective with kernel the graph of the action of $\Gamma'$ on $\Gamma$, the good truncation $\tau_{\le 0} \End^\bullet_\Lambda(Y)$ is isomorphic to $Q$ as a dg algebra, and $\REnd_\Lambda(Y) \simeq Q$.
\item The objects $P_v$ and $Y$ generate $\per \Lambda$. In $\Dcat(\Mod \Lambda)$, setting $P_v^\perp := \{ Z \in \Dcat(\Mod \Lambda) \mid \RHom_\Lambda(P_v, Z) \simeq 0 \}$, we have $P_v^\perp = \Loc(Y)$ (the smallest localizing subcategory containing $Y$), and $\RHom_\Lambda(Y, -) \colon P_v^\perp \xrightarrow{\sim} \Dcat(Q)$ is a triangle equivalence.
\item For any $X \in \modcat \Gamma$ with inflation $N$, the complex $\Hom^\bullet_\Lambda(Y, N)$ is $X$ concentrated in degree $0$, with $\tau_{\le 0} \End^\bullet_\Lambda(Y) \cong Q$ acting through $Q \to \Gamma$. Thus, for all $X, X' \in \modcat \Gamma$ with inflations $N, N'$, we have $\RHom_\Lambda(N, N') \simeq \RHom_Q(X, X')$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $Y^{-1} := \Gamma \otimes P_v$ and $Y^0 := P_{\bar{v}}$, with differential $d := \ev \colon Y^{-1} \to Y^0$.

\smallskip
\noindent\textup{(1)} Since $\Hom_\Lambda(P_v, Y^0) \cong \bar{v}\Lambda v = \Gamma$ and $\Hom_\Lambda(P_v, Y^{-1}) \cong \Gamma \otimes \End_\Lambda(P_v) \cong \Gamma$, applying $\Hom_\Lambda(P_v, -)$ to $Y$ gives the identity map $\Gamma \xrightarrow{\id_\Gamma} \Gamma$. Thus $\RHom_\Lambda(P_v, Y) \simeq 0$.

\smallskip
\noindent\textup{(2)} A $\Lambda$-linear map $Y^0 \to Y^{-1}$ is a sum of maps $h_{f, g} \colon x \mapsto f \otimes gx$ with $f \in \Gamma$ and $g \in D\Gamma$, giving $\Hom_\Lambda(Y^0, Y^{-1}) \cong \Gamma \otimes D\Gamma$. Degree-$0$ endomorphisms are pairs $(t', \phi) \in \Gamma' \oplus \End_k(\Gamma)$ acting on $Y^0$ and $Y^{-1}$, respectively, and a map $Y^{-1} \to Y^0$ is determined by its restriction to $\Gamma \otimes v$, giving $\Hom_\Lambda(Y^{-1}, Y^0) \cong \End_k(\Gamma)$. Since $(v\Lambda\bar{v})(\bar{v}\Lambda v) = 0$, we have $h_{f, g} \circ d = 0$, hence the commutator differential gives
\[
d \circ h_{f, g} + h_{f, g} \circ d = (\mu(f \otimes g), 0),
\qquad
d \circ \phi - t' \circ d \longmapsto \phi - \mathrm{L}_{t'}.
\]
The second differential is clearly surjective, with kernel consisting of the pairs $(t', \mathrm{L}_{t'})$ for $t' \in \Gamma'$. Since $J$ acts as zero on $\bar{v}\Lambda v = \Gamma$, we have $\mathrm{L}_{\mu(u)} = 0$ for all $u \in \Gamma \otimes D\Gamma$, thus we obtain a commutative diagram of complexes
\[
\begin{tikzcd}[column sep=huge]
Q \colon &[-2.2em] \Gamma \otimes D\Gamma \arrow[r, "\mu"] \arrow[d, equal]
  & \Gamma' \arrow[r] \arrow[d, "{t' \mapsto (t', \mathrm{L}_{t'})}"']
  & 0 \arrow[d] \\
\End^\bullet_\Lambda(Y) \colon & \Gamma \otimes D\Gamma \arrow[r, "{(\mu, 0)}"']
  & \Gamma' \oplus \End_k(\Gamma) \arrow[r, "{(t', \phi) \mapsto \phi - \mathrm{L}_{t'}}"']
  & \End_k(\Gamma)
\end{tikzcd}
\]
Composition by $(t', \mathrm{L}_{t'})$ acts on the left of $\Gamma$ and on the right of $D\Gamma$ through $\Gamma' \to \Gamma$, and products of two elements of degree $-1$ are zero for degree reasons. Thus $Q$ is isomorphic as a dg algebra to the good truncation $\tau_{\le 0} \End^\bullet_\Lambda(Y)$. Since the second differential of $\End^\bullet_\Lambda(Y)$ is surjective, the inclusion $\tau_{\le 0} \End^\bullet_\Lambda(Y) \hookrightarrow \End^\bullet_\Lambda(Y)$ is a quasi-isomorphism, giving $\REnd_\Lambda(Y) \simeq Q$.

\smallskip
\noindent\textup{(3)} From the cone triangle of $\ev$, we have $P_{\bar{v}} \in \thick(P_v, Y)$, thus $\Lambda = P_v \oplus P_{\bar{v}} \in \thick(P_v, Y)$ and $\thick(P_v, Y) = \per \Lambda$. Both $P_v$ and $Y$ are compact in $\Dcat(\Mod \Lambda)$. Using the left $Q$-action on $Y$ from \textup{(2)}, we have a derived adjunction
\[
- \Lotimes_Q Y \colon \Dcat(Q) \rightleftarrows \Dcat(\Mod \Lambda) \colon \RHom_\Lambda(Y, -).
\]
By \textup{(2)}, the unit is an isomorphism on $Q$. Since $Q$ generates $\Dcat(Q)$ as a localizing subcategory and both functors preserve arbitrary coproducts, the unit is an isomorphism on all of $\Dcat(Q)$ (see \cite[Theorem~3.8(c)]{Kell}). Thus $- \Lotimes_Q Y$ induces an equivalence $\Dcat(Q) \xrightarrow{\sim} \Loc(Y)$. By \textup{(1)} and compactness of $P_v$, we have $\Loc(Y) \subseteq P_v^\perp$. Conversely, let $Z \in P_v^\perp$. The cone of the counit $\RHom_\Lambda(Y, Z) \Lotimes_Q Y \to Z$ still lies in $P_v^\perp$, and is killed by $\RHom_\Lambda(Y, -)$ because the unit is an isomorphism. Since $P_v$ and $Y$ generate $\per \Lambda$, this cone is right orthogonal to $\Lambda$ in every degree, hence is zero. Therefore, $P_v^\perp = \Loc(Y)$ and $\RHom_\Lambda(Y, -)$ restricts to an equivalence $P_v^\perp \xrightarrow{\sim} \Dcat(Q)$.

\smallskip
\noindent\textup{(4)} Since $Nv = 0$, we have $\RHom_\Lambda(P_v, N) = 0$ (thus $N \in P_v^\perp$) and also $\Hom_\Lambda(Y^{-1}, N) \cong \Hom_k(\Gamma, Nv) = 0$. Thus $\Hom^\bullet_\Lambda(Y, N)$ is concentrated in degree $0$, where it is $\Hom_\Lambda(P_{\bar{v}}, N) \cong N\bar{v} = X$, with precomposition by $(t', \mathrm{L}_{t'})$ acting through $\Gamma' \to \Gamma$. By \textup{(3)}, the counit $X \Lotimes_Q Y \to N$ is an isomorphism, and derived tensor--Hom adjunction gives $\RHom_\Lambda(N, N') \simeq \RHom_Q(X, X')$.
\end{proof}

\begin{remark}\label{rem:mutation-role}
Proposition~\ref{prop:mutation-Q} explains the conceptual origin of $\Lambda$ in terms of mutation \cite[Proposition~1.5]{BK} and the derived quotient by an idempotent \cite[Section~3.1]{Dri}, \cite[Proposition~9.6]{BCL}, \cite[Proposition~3.1.14]{Boo}. Compare also the $\bar{v}$-corner of the two-term model in \cite[Proposition~6.7]{Chen}.
\end{remark}

\end{document}